\documentclass[11pt]{article}
\usepackage[margin=1.05in]{geometry}
\usepackage{mathtools,amssymb,amsthm,booktabs,array,longtable}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\definecolor{walkBlue}{HTML}{225A73}
\definecolor{walkRust}{HTML}{9B4930}
\definecolor{walkPale}{HTML}{E8F1F4}
\newcommand{\statementplace}{\ifnum\value{subsection}>0 \thesubsection\else\thesection\fi}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\theoremstyle{definition}
\newtheorem{verification}{Claim}

\numberwithin{equation}{section}
\DeclareMathOperator{\tr}{tr}
\newcommand{\mean}[3]{\langle f_{#1}\rangle_{#2,#3}}
\newcommand{\Amar}{A_{\mathrm{mar}}}
\newcommand{\arcmean}{\langle f\rangle_{\mathrm{arc}}}
\newcommand{\signedcount}{\sum_{j=0}^{N-1}\epsilon_j}
\newcommand{\SL}{\mathrm{SL}_2(\mathbb R)}
\newcommand{\slR}{\mathfrak{sl}_2(\mathbb R)}
\newcommand{\hs}{\mathfrak h^*}
\newcommand{\hc}{\mathfrak h^{**}}
\newcommand{\Ao}{A_{\mathrm{oct}}}
\newcommand{\e}{\mathbf e}
\newcommand{\word}[1]{\texttt{#1}}

\newcommand{\pair}[2]{\langle #1,#2\rangle}
\title{Streamlining Three Recent Proofs of the Reinhardt Conjecture}
\author{}
\date{}

\hypersetup{pdftitle={Streamlining Three Recent Proofs of the Reinhardt Conjecture (v102)},pdfsubject={The Reinhardt conjecture and its computational verification}}
\begin{document}
\maketitle
\begin{abstract}
The Reinhardt Conjecture states that, among centrally symmetric planar convex
disks, the smoothed regular octagon minimizes the density of the densest packing,
with equality precisely for its invertible affine images.
Three long proofs were announced in November 2026, by The-Anh Vu-Le, Lucas
Schmutz, and Fei Xue. Our purpose is to streamline these proofs by combining
their ideas in a single argument. In the optimal-control formulation of Hales
and Vajjha, a minimizer gives a finite walk on a triangle. The conserved
momentum defines a quadratic form on the plane of the disk. Its values along
the straight edges express stationarity of the area. In a walk with switches
in both directions, a visit of least active margin forces a second reverse
center nearby. Stationarity there excludes such a minimizer. In an all-forward
walk, the form bounds the sum of two adjacent angles. Winding then forces
exactly four visits. Among the resulting four-arc periods the smoothed
octagon uniquely minimizes area up to cyclic offset. The accompanying
verification package gives exact checks for the finite calculations.
\end{abstract}
\tableofcontents

\section{The packing theorem}
In 1934 Reinhardt conjectured that the centrally symmetric planar convex disk
of least maximal packing density is the regular octagon with its corners
rounded by hyperbolic arcs \cite{reinhardt1934}. Mahler related the problem to
critical lattices and circumscribed hexagons \cite{mahlerarea,mahlerhex}.
Fejes T\'oth proved that lattice and unrestricted packing densities agree for
these disks \cite{fejestoth1950}. Hales developed a variational formulation
\cite{hales2011} and an optimal-control formulation \cite{hales2017}.
Vajjha confined minimizers to a compact region of the state space
\cite[Theorem~2.3.15]{vajjha2022}. Hales and Vajjha developed the geometric
reduction and the analysis of optimal controls in \emph{Packings of Smoothed
Polygons} (PSP) \cite{psp}.

In November 2026 Vu-Le, Schmutz, and Xue announced proofs of the conjecture
\cite{vule,schmutz,xue}. From Schmutz we use the five-dimensional reduced
Pontryagin system and the one-sided restriction to an edge of the control
triangle. From Vu-Le's Lean development we take the description of a finite
period as a walk, its signed area sum in adjacent margins, and the quadratic
form obtained by measuring the conserved momentum along the straight edges
of the disk. Vu-Le's analysis also pairs the reverse switches and marks
a visit of least active margin. Both Vu-Le and Xue use area to bound the
momentum determinant and compare areas throughout the family of closed
four-arc motions. Xue's use of cost bounds on short windows also informs
the local comparisons below.

Two further reductions account for much of the shortening. In a mixed
walk the smaller neighbor of a least-margin visit determines which way to
look for a second reverse center. Exactly two turns intervene, so one
stationarity test at that center suffices. For a forward walk we measure
the momentum in the moving tangent frame. The two visits incident to a
switch then give a bound on the sum of their angles in the metric defined
by the momentum. The winding identity converts this local bound into a
count of four visits.

For a planar convex disk $K$ let $\delta(K)$ be the supremum of the
densities of packings by congruent copies of $K$. Write $K_{\rm oct}$ for
the smoothed octagon: in the regular octagon of inradius one, with
$\operatorname{dist}_r^{\rm oct}$ the inward distance to side $r$, the corner between sides
$r,r+1$ is replaced by the arc of
$\operatorname{dist}_{r-1}^{\rm oct}\operatorname{dist}_{r+2}^{\rm oct}=\sqrt2/4$ tangent to these two sides.

\begin{theorem}[The Reinhardt conjecture]\label{thm:reinhardt}
Every centrally symmetric planar convex disk $K$ satisfies
\[
  \delta(K)\ge\delta_{\rm oct}
      \coloneqq\frac{8-4\sqrt2-\log 2}{2\sqrt2-1},
\]
with equality exactly for the invertible affine images of $K_{\rm oct}$.
\end{theorem}

Section~\ref{sec:setup} recalls the control formulation.
Section~\ref{sec:walks} reduces the theorem to three propositions on
walks, and Sections~\ref{app:reduction}--\ref{app:terminal} prove them.
The forward argument in Section~\ref{app:forward-long} reads two
consecutive edge angles in the switch metric and compares their sum
with the winding of the period. Section~\ref{app:verification} lists
the exact claims used in the proof.

\section{The control problem}\label{sec:setup}

\subsection{Frame, state and margins}
In the normalization of a least-density disk, a family of circumscribed
centrally symmetric hexagons of least area has its edge midpoints on the
boundary \cite[Sections~2.2 and~2.4]{psp}. Distinguish the circumscribed
hexagon from the inscribed hexagon formed by its midpoints. In reference
position the latter has vertices $\mathbf s_r^*=R^r(1,0)^t$ for $r$ mod~6,
where $R$ rotates through $\pi/3$. The contact frame $g(t)\in\SL$ carries
these six reference points to the six moving midpoints. Two successive
midpoints $\mathbf u,\mathbf v$ determine the area of the circumscribed
hexagon: if its first three vertices are $\mathbf a,\mathbf b,\mathbf c$,
the polygon area formula gives
\[
 4\det(\mathbf u,\mathbf v)=\det(\mathbf a+\mathbf b,\mathbf b+\mathbf c)
 =\det(\mathbf a,\mathbf b)+\det(\mathbf a,\mathbf c)+\det(\mathbf b,\mathbf c).
\]
Consequently the circumscribed hexagon always has area
$4\det(\mathbf s_0^*,\mathbf s_1^*)=\sqrt{12}$.
The state is $X=g^{-1}\dot g$. One period of duration $t_f$ carries the
reference midpoints to their next positions, $g(t_f)=R$
(Figure~\ref{fig:contact-frame}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line cap=round,line join=round]
  \foreach \column in {0,5} {
    \begin{scope}[xshift=\column cm]
      \fill[walkPale!55] (30:1.1547) -- (90:1.1547) -- (150:1.1547)
        -- (210:1.1547) -- (270:1.1547) -- (330:1.1547) -- cycle;
      \draw[thick] (30:1.1547) -- (90:1.1547) -- (150:1.1547)
        -- (210:1.1547) -- (270:1.1547) -- (330:1.1547) -- cycle;
      \draw[dashed,walkBlue!55] (0:1) -- (60:1) -- (120:1) -- (180:1)
        -- (240:1) -- (300:1) -- cycle;
      \foreach \angle in {0,60,120,180,240,300}
        \fill[black!65] (\angle:1) circle (1.4pt);
    \end{scope}
  }
  \node at (0,1.53) {start of period};
  \node at (5,1.53) {end of period};
  \fill[walkRust] (0:1) circle (2.3pt);
  \fill[walkBlue] (60:1) circle (2.3pt);
  \node[anchor=west,walkRust] at (1.12,0) {$\mathbf s_0^*$};
  \node[anchor=south west,walkBlue] at (.51,.91) {$\mathbf s_1^*$};
  \draw[-{Stealth[length=2.5mm]},thick,walkRust] (0:.67)
     arc[start angle=0,end angle=60,radius=.67];
  \draw[-{Stealth[length=2.5mm]},thick] (1.91,0) -- (3.62,0)
    node[midway,above=2pt] {one period};
  \begin{scope}[xshift=5cm]
    \fill[walkRust] (60:1) circle (2.3pt);
    \fill[walkBlue] (120:1) circle (2.3pt);
    \node[anchor=south west,walkRust] at (.51,.91) {$R\mathbf s_0^*=\mathbf s_1^*$};
    \node[anchor=south east,walkBlue] at (-.51,.91) {$R\mathbf s_1^*=\mathbf s_2^*$};
  \end{scope}
\end{tikzpicture}
\caption{The solid outline is the circumscribed reference hexagon. Its six
edge midpoints form the dashed inscribed hexagon. After a period the midpoint
labels have advanced by one.}
\label{fig:contact-frame}
\end{figure}

We use the coordinates of PSP \cite[Sections~3.1--3.6 and~4.1--4.4]{psp}.
Let $\pair{A}{B}\coloneqq\tr(AB)$ on $\slR$, $a_*\coloneqq1/\sqrt3$, and
\[
 J\coloneqq\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 R\coloneqq\exp(\pi J/3),\qquad
 \Phi(x,y)\coloneqq\frac1y\begin{pmatrix}x&-x^2-y^2\\1&-x\end{pmatrix}.
\]
Conjugation on the orbit of $J$ is the fractional linear action on the
upper half-plane via $X=\Phi(x,y)$. The state lies over the ideal triangle
$\hs\coloneqq\{x+iy:y>0,\ |x|<a_*,\ x^2+y^2>a_*^2\}$, whose center is
$i=\Phi^{-1}(J)$ and whose sides are permuted by $R$.
The control set is $U_T\coloneqq\{\mathbf u\in\mathbb R^3:u_i\ge0,\ \sum u_i=1\}$
with vertices $\e_i$ and control indices read mod~3. We label a vertex
by the index of its nonzero coordinate, so $\e_i$ here is the vertex
denoted $\e_{i+1}$ in PSP's one-based vertex notation. Put
\[
 \begin{gathered}
 Z_{\mathbf u}\coloneqq\begin{pmatrix}a_*(u_1-u_2)&(u_0-2u_1-2u_2)/3\\
                     u_0&a_*(u_2-u_1)\end{pmatrix},\\
 p_{\mathbf u}(X)\coloneqq-\sqrt3\pair{X}{Z_{\mathbf u}},\qquad P_{\mathbf u}\coloneqq-\sqrt3 Z_{\mathbf u}/p_{\mathbf u}(X),\qquad P_i\coloneqq P_{\e_i}.
 \end{gathered}
\]
The \emph{margin} for control $i$ is $p_i(X)\coloneqq p_{\e_i}(X)$; we use
the same formula for the linear coordinates $p_i$ on all of $\slR$. Explicitly
\begin{equation}\label{eq:margin-coordinates}
 p_0=\frac{\sqrt3(x^2+y^2-a_*^2)}y,\qquad
 p_1=\frac{2(a_*-x)}y,\qquad p_2=\frac{2(a_*+x)}y,
\end{equation}
so side $0$ is the semicircle and sides $1,2$ are the right and left
vertical lines. In PSP's star functions
$(p_0,p_1,p_2)=2(\rho_2^{\rm PSP},\rho_1^{\rm PSP},\rho_0^{\rm PSP})$
\cite[Corollary~3.1.6]{psp}.

\begin{lemma}[Hyperbolic dictionary]\label{lem:dictionary}
Let $X=\Phi(z)$ with $z\in\hs$, and let $\operatorname{dist}_i^{\rm hyp}(z)$ be the hyperbolic distance from $z$ to side $i$. Then
\begin{equation}\label{eq:margin-distance}
 \begin{gathered}
 p_i(X)=2\sinh \operatorname{dist}_i^{\rm hyp}(z),\qquad
 p_0p_1+p_1p_2+p_2p_0=4,\\
 \tfrac{\sqrt3}2(p_0+p_1+p_2)=-\tfrac32\tr(JX)=3\cosh\operatorname{dist}(z,i).
 \end{gathered}
\end{equation}
On all of $\slR$ the quadric identity reads $p_0p_1+p_1p_2+p_2p_0=4\det X$.
\end{lemma}
\begin{proof}
For the vertical line $x=b$ the distance formula gives $\sinh(\operatorname{dist}_i^{\rm hyp}(z))=|x-b|/y$.
The isometry $z\mapsto(z+a_*)/(a_*-z)$ sends the circular side to the
imaginary axis, and at the image $w$ one finds
$-\Re w/\Im w=(x^2+y^2-a_*^2)/(2a_*y)$. The quadric and the sum follow from
\eqref{eq:margin-coordinates}, and $-\tr(JX)/2=(x^2+y^2+1)/(2y)$ is the
hyperbolic cosine of the distance from $z$ to $i$.
\end{proof}

A \emph{vertex arc} is an interval of positive duration on which the
control is one vertex $\e_i$ almost everywhere; its \emph{active margin}
is $p_i(X)$. It is constant on the arc because $P_i$ is a multiple of
$Z_{\e_i}$ and $\tr(Z_{\e_i}[P_i,X])=0$. Thus the state runs along a curve
at fixed distance from side $i$ (Figure~\ref{fig:active-margin}),
approaching side $i-1$ and receding from side $i+1$.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.40,font=\small,line cap=round,line join=round]
  \fill[walkPale!75] (-1,3.04) -- (1,3.04) -- (1,0)
    arc[start angle=0,end angle=180,radius=1] -- cycle;
  \draw[black!50] (-1.35,0) -- (1.35,0);
  \draw[thick] (-1,0) -- (-1,3.04);
  \draw[thick] (1,0) -- (1,3.04);
  \draw[thick] (1,0) arc[start angle=0,end angle=180,radius=1];
  \node[above] at (-1,3.04) {side $2$};
  \node[above] at (1,3.04) {side $1$};
  \node[below] at (0,.93) {side $0$};
  \node[below] at (-1,-.035) {$-a_*$};
  \node[below] at (1,-.035) {$a_*$};
  \draw[walkRust!60,densely dashed] (.30,1.12) -- (1,0);
  \draw[walkRust,very thick,-{Stealth[length=2.7mm]}]
      (-.77,2.832) -- (.30,1.12);
  \foreach \gap/\point in {1.5/z,0.8/{z'}} {
    \pgfmathsetmacro{\radius}{\gap*sqrt(1+1.6^2)}
    \pgfmathsetmacro{\height}{1.6*\gap}
    \pgfmathsetmacro{\abscissa}{1-\gap}
    \pgfmathsetmacro{\startangle}{180-atan(1.6)}
    \draw[walkBlue,thick,dashed] (\abscissa,\height)
        arc[start angle=\startangle,end angle=90,radius=\radius];
    \fill[walkBlue] (1,\radius) circle (1.3pt);
    \fill[walkRust] (\abscissa,\height) circle (1.8pt)
        node[anchor=north east,inner sep=3pt] {$\point$};
  }
  \node[anchor=east,text=walkRust,text width=1.7cm,align=right]
       at (-1.18,2.04) {arc with\\control $\e_1$};
  \draw[walkRust] (-1.12,2.04) -- (-.34,2.04);
  \node[anchor=west,text=walkBlue,text width=3.0cm,align=left]
       at (1.20,2.07) {equal hyperbolic\\distances to side $1$};
\end{tikzpicture}
\caption{On a vertex arc with control $\e_1$, the state moves along a
straight ray in the half-plane chart toward the ideal endpoint $a_*$.
The two dashed perpendiculars have the same hyperbolic length. Their
Euclidean sizes differ because the height above the real axis also
decreases along the arc. The continuation of the ray is shown dashed.}
\label{fig:active-margin}
\end{figure}%

For free terminal time $t_f>0$, a measurable control determines an
\emph{admissible motion} if the absolutely continuous frame and state satisfy
\begin{equation}\label{eq:problem}
 \dot g=gX,\qquad \dot X=[P_{\mathbf u},X],\qquad
 g(0)=I,\quad g(t_f)=R,\quad X(t_f)=R^{-1}X(0)R,
\end{equation}
where the differential equations hold almost everywhere,
$g(t)\in\SL$, and $X$ lies over $\hs$ \cite[Sections~3.2 and~4.6]{psp}.
Extend a period by $g(t+t_f)=g(t)R$ and $X(t+t_f)=R^{-1}X(t)R$.
The conjugation of the state is the \emph{twist}. It advances the
control labels by one mod~3, which we call the \emph{offset}.
By Green's theorem, the area of a centrally symmetric planar convex disk
with positively oriented boundary is \(\tfrac12\int_{\partial K}(x\,dy-y\,dx)\).
For the normalized disk, the six oriented contact paths \(g(t)\mathbf s_r^*\), \(0\le r<6\), together trace this
boundary over one period of the frame. Summing their contributions gives
the area functional
\begin{equation}\label{eq:area}
 A\coloneqq\int_0^{t_f} \alpha(X(t))\,dt,\qquad
 \alpha(X)\coloneqq-\tfrac32\tr(JX)=\tfrac{\sqrt3}2(p_0+p_1+p_2)\ge3,
\end{equation}
by Lemma~\ref{lem:dictionary}. Write $\Ao\coloneqq\sqrt{12}\,\delta_{\rm oct}<\pi$.

\subsection{Polar angle and recovery of the disk}
\begin{definition}[Polar angle]\label{def:polar}
For a continuous path \(g(t)\in\SL\), take the polar decomposition
\(g(t)=\exp(\theta(t)J) B(t)\), where \(B(t)\) is symmetric positive
definite. A \emph{polar angle} of the path is a continuous real lift
\(\theta\) of the rotation angle. Any two lifts differ by a constant
multiple of \(2\pi\), so the advance \(\theta(t_2)-\theta(t_1)\) is
well-defined along the specified path.
\end{definition}

\begin{lemma}[Polar speed and one boundary traversal]\label{lem:reconstructed-area}
Fix $h\in\SL$ independently of time. For $g'=h^{-1}g$ put
$r=-\tr(JX)/2$ and $r'=-\tr(Jg'X(g')^{-1})/2$.
Both are positive. The polar angle of $g'$ satisfies, almost everywhere,
\[
   0<\dot\theta\le\frac{2rr'}{r+r'}<2r .
\]
If $A<\pi$, the contact curve $t\mapsto g(t)\mathbf s_0^*$ runs once
around a centrally symmetric convex disk in time $6t_f$, with nondecreasing
tangent angle. The disk has area $A$ and packing density $A/\sqrt{12}$.
\end{lemma}
\begin{proof}
Write $g'=\exp(\theta J)B$. The matrix $-JX$ is positive definite by the
formula for $\Phi$. We have $2r=\tr(-JX)$ and
$2r'=\tr(B^{-2}(-JX))$, since $BJB=J$.
The equation $\dot g'=g'X$ gives $\dot\theta JB+\dot B=BX$.
Take the trace after multiplication by $-J$. The symmetry of $\dot B$
and the relation $BJ=JB^{-1}$ give
\[
 \dot\theta=\frac{\tr(B^{-1}(-JX))}{\tr B}.
\]
Cayley--Hamilton gives $I+B^{-2}=(\tr B)B^{-1}$.
Cauchy--Schwarz in the inner product
$(U,V)\mapsto\tr(U^tV(-JX))$, applied to $I,B^{-1}$, now yields
\[
 (r+r')\dot\theta=\tfrac12[\tr(B^{-1}(-JX))]^2\le 2rr'.
\]

Take $h=I$. Since $g(0)=I$ and $g(t_f)=R$, the advance is congruent
to $\pi/3$ modulo $2\pi$. It is less than $2A/3<2\pi/3$, so it is
exactly $\pi/3$. Contract the positive polar factor by $B\mapsto B^s$,
$1\ge s\ge0$, fixing both endpoints. The frame thus belongs to the
homotopy class of the rotation from $I$ to $R$ through $\pi/3$.
The reconstruction theorem gives a centrally symmetric disk with these
boundary contacts, critical determinant $\sqrt3/2$, and area $A$
\cite[Sections~2.2--2.3]{hales2017}, \cite[Proposition~2.3(c)]{schmutz}.
The contact makes one circuit: its position angle increases since
$\det(\mathbf s_0^*,X\mathbf s_0^*)>0$, and the polar homotopy over six
periods gives it degree one. Convexity gives the nondecreasing tangent
angle. The packing formula gives $\delta=A/\sqrt{12}$
\cite[Theorem~2.2.2]{psp}.
\end{proof}
\subsection{Geometric reduction and compact core}
We use the following facts \cite[Chapters~2--5]{psp}.
\begin{itemize}
\item A least-density disk $K$ exists and admits the normalization by
contacts above. Its frame and state satisfy \eqref{eq:problem}, and
its area \eqref{eq:area} is $\sqrt{12}\,\delta(K)$.
\item An admissible motion of area $A<\pi$ reconstructs a centrally
symmetric disk of area $A$ and packing density $A/\sqrt{12}$
(Lemma~\ref{lem:reconstructed-area}).
\item At an area minimizer the state is confined to Vajjha's compact core
$\hc$ \cite[Theorem~2.3.15]{vajjha2022},
\cite[Definition~5.0.1, Theorem~5.0.2]{psp}. The numerical consequence
used at the second reverse center in Section~\ref{app:mixed} is
\begin{equation}\label{eq:core}
             p_i(X)\ge 2/15\qquad(i=0,1,2).
\end{equation}
By \eqref{eq:margin-distance} this keeps the state at least
$\operatorname{arsinh}(1/15)$ from each side.
\item The octagon is realized by four equal arcs with labels $2,0,1,2$
starting at $\Phi(0,y_0)$, $y_0^2=(2\sqrt2-1)/3$, each of duration
$\Delta t_{\rm oct}\coloneqq\log2/(2\sqrt{2\sqrt2-1})$, with area $\Ao$
\cite[Section~7.5]{psp}.
\end{itemize}
Hence the normalized realization of a least-density disk is a global
minimizer of \eqref{eq:problem}, of area at most $\Ao$: a trajectory of
smaller area would be below $\pi$ and reconstruct a disk of smaller density.

\subsection{Maximum principle}\label{sec:maximum}
Apply the free-time maximum principle on $\SL\times\hs$
\cite[Sections~6.2--6.7]{psp}, with the
state $X$ on its two-dimensional orbit. In the trace pairing its
covector has a unique representative $\Lambda_2$ orthogonal to $X$.
Use $\Lambda_R\coloneqq-[X,\Lambda_2]$ as the state costate. The commutator is
invertible on this tangent plane since its square is $-4$ there.
The frame costate $\Lambda_1$ is left-trivialized. The area multiplier is
$k_0\ge0$, equal to $-\lambda_{\rm cost}$ in PSP's sign convention.
Write $L\coloneqq\Lambda_1+\tfrac32 k_0J$ for the shifted frame costate. The
Hamiltonian and equations are
\begin{align}
 \mathcal H_{\mathbf u}&\coloneqq\pair{L}{X}-\pair{\Lambda_R}{P_{\mathbf u}},
          \label{eq:hamiltonian}\\
 \dot\Lambda_1&=[\Lambda_1,X],\qquad
 \dot\Lambda_R=[P_{\mathbf u},\Lambda_R]-\pair{\Lambda_R}{P_{\mathbf u}}[P_{\mathbf u},X]
               -[L,X].\label{eq:costates}
\end{align}
The costates are absolutely continuous, $\pair{\Lambda_R}{X}=0$, and
$(k_0,\Lambda_1,\Lambda_R)$ is nonzero. The state term of the Hamiltonian
comes from $\tr(\Lambda_2[P_{\mathbf u},X])=-\tr(\Lambda_RP_{\mathbf u})$.
Differentiating the state field in a direction $Y$ gives
$[P_{\mathbf u},Y]-\tr(P_{\mathbf u}Y)[P_{\mathbf u},X]$. Its adjoint gives the equation for
$\Lambda_2$ modulo the normal line spanned by $X$. Commuting with $X$
and differentiating $\Lambda_R=-[X,\Lambda_2]$ gives
\eqref{eq:costates} in the reduced variables.

The frame costate obeys the same endpoint conjugation as $X$ because
$g\Lambda_1g^{-1}$ is constant. Write $d\coloneqq\det\Lambda_1$ for its
conserved determinant and $d_1\coloneqq\sqrt{|d|}$ for its scale
\cite[Sections~7.5 and~10.1]{psp}.
For a smooth endpoint variation, write $\partial_\lambda$ for the derivative at $\lambda=0$. Then
$\partial_\lambda X(t_f)=R^{-1}\partial_\lambda X(0)R$. Transversality on this coupled endpoint
condition gives $\Lambda_2(t_f)=R^{-1}\Lambda_2(0)R$ in the orthogonal
representatives, hence the same twist for $\Lambda_R$.
This is the reduced maximum principle used by Schmutz
\cite[Section~2]{schmutz}, with the area multiplier sign chosen here
as in \eqref{eq:hamiltonian}.

A motion equipped with these costates and the area multiplier has a
\emph{Pontryagin lift}. The maximized Hamiltonian is zero and the control
attains this maximum almost everywhere. In fact
\[
 P_{\mathbf u}=\sum_i\frac{u_i p_i(X)}{p_{\mathbf u}(X)}P_{\e_i},
\]
so the Hamiltonian is a convex combination of its vertex values. Every
vertex Hamiltonian is nonpositive at every time by continuity. The
Hamiltonian of an active arc vanishes along the whole closed arc, including
its two ends. A lift with $k_0>0$ can be rescaled to $k_0=1$ and is called
normal. The case $k_0=0$ is abnormal.
For the individual vertex values it is convenient to use
\[
 \widehat\chi_i\coloneqq p_i(X)\mathcal H_{\e_i}.
\]
The weight is positive, so $\widehat\chi_i$ has the same sign and zeros
as the vertex Hamiltonian. In PSP the switching function $\chi_{ij}$ is
the difference $\mathcal H_{\e_i}-\mathcal H_{\e_j}$ along an arc of
control $\e_i$ \cite[Section~7.5]{psp}.

\section{The endgame as walks on a triangle}\label{sec:walks}
A vertex arc is a \emph{visit} to a vertex of the triangle with labels
$0,1,2$. Merge successive arcs with the same control and number the visits
in time order. A \emph{switch} is a directed edge from one visit to the next.
We call $i\to i+1$ \emph{forward} and $i\to i-1$ \emph{reverse}, with
labels read modulo three. A \emph{run} is a maximal string of switches in the
same direction. A \emph{turn visit} has opposite incoming and outgoing
directions, a \emph{reverse center} has two reverse switches, and a walk
is \emph{mixed} if both directions occur.

Choose a switch as the period cut and let $N$ be the number of visits
in a period. Visit $k$ has label $i_k$, starts at $t_k$, and its outgoing
switch at $t_{k+1}$ has sign $\epsilon_k=\pm1$ (forward/reverse). By the
offset return,
\begin{equation}\label{eq:walk-twist}
                  i_{k+N}=i_k+1 \pmod 3,\qquad
                  t_{k+N}=t_k+t_f ,
\end{equation}
so $\sum_{k<N}\epsilon_k\equiv1\pmod 3$. A \emph{window} is a block of
consecutive visits of the extended walk and can cross the cut. The octagon
has walk \word{01201}. The last digit is the first label after the cut, so
this word records four arcs. The duration, active margin and arc factor of visit
$k$, and the position parameter within it, are
\begin{equation}\label{eq:visit-data}
 \Delta t_k\coloneqq t_{k+1}-t_k,\quad
 p[k]\coloneqq p_{i_k}(X(t_k)),\quad q_k\coloneqq\exp(2\Delta t_k/p[k]),\quad
 q(t)\coloneqq\exp(2(t-t_k)/p[k]).
\end{equation}
In hyperbolic terms, visit $k$ translates the state along side $i_k$
through the distance $\log q_k$.
The \emph{arc area contribution} $A_k\coloneqq\int_{t_k}^{t_{k+1}}\alpha(X(t))\,dt$ is the
contribution of visit $k$ to $A$. Margins, durations, factors, arc area contributions
and signs repeat with period $N$; only the labels are offset.

A walk is \emph{normal} if its period has a normal Pontryagin lift
($k_0=1$) and \emph{competitive} if its area is at most $\Ao$.
Sections~\ref{app:reduction} and~\ref{app:arc} show that every minimizer is
a competitive normal walk in the compact core.

\subsection{Reverse runs}

\begin{proposition}[Reverse steps]\label{prop:reverse}
In a normal walk every reverse step belongs to a run of exactly two.
\end{proposition}
For example, the walks \word{0101} and \word{0210} are disallowed.

\subsection{Mixed periods}

\begin{proposition}[Mixed directions]\label{prop:mixed}
A competitive normal walk whose active margins are all at least $2/15$ has only forward steps.
\end{proposition}

\subsection{Forward periods}

\begin{proposition}[Forward steps]\label{prop:terminal}
A competitive normal walk with only forward steps has four arcs and
realizes the smoothed octagon, up to cyclic offset.
\end{proposition}

Three geometric facts organize the proof. The first is hyperbolic. The state
is a point of the ideal triangle, its margins measure its distances to
the three sides (Lemma~\ref{lem:dictionary}), and a vertex arc is a
translation along one side. So a walk is recorded by its active margins
$p[k]$, and its area is the sum over the switches of one function of the
two adjacent margins (Lemma~\ref{lem:signed-area}). The second is the
shape of the disk. Its boundary consists of straight edges and curved
arcs. Each visit draws a pair of opposite arcs, and each switch lies on an
edge (Section~\ref{app:arc}). The third is the \emph{switch form} $S$, the
conserved momentum of the frame read as a quadratic form on the plane of
the disk and measured along the edges (Lemma~\ref{lem:switch-form}). In
these terms the maximum principle is a multiplier rule: the active margins
are a critical point of the area under the condition that the disk closes
up, with $S$ as the multiplier, and inserting a visit of another control
does not lower the area to first order
(Lemmas~\ref{lem:multiplier}--\ref{lem:stationary}). Finally $S$ is
positive definite, hence a Euclidean structure on the plane of the disk.
The area bounds its determinant, and the total turning of the edges fixes a sum of angles in this metric (Sections~\ref{app:reverse} and~\ref{app:budget}).

The propositions are proved in Sections~\ref{app:reverse}, \ref{app:mixed}
and \ref{app:forward-long}--\ref{app:terminal}. For
Proposition~\ref{prop:mixed} one marks a visit of least active margin. The preceding turn bounds the
switch form at that center. On the side of the smaller neighboring turn,
this bound forces a short connection to a second reverse center, where
stationarity conflicts with the competitive scale bound. For
Proposition~\ref{prop:terminal}, an all-forward period has \(1,4,7,\ldots\)
visits by \eqref{eq:walk-twist}. At seven or more visits winding requires
some pair of adjacent angles to sum to at least \(4\pi/7\). The determinant
cap and stationarity on the two incident visits put every such sum below
\(4\pi/7\). A single visit is excluded by the switch-vector return (Lemma~\ref{lem:switch-winding}).

\begin{proof}[Proof of Theorem~\ref{thm:reinhardt}]
Realize a least-density disk as a global minimizer of \eqref{eq:problem}
of area at most $\Ao$ (Section~\ref{sec:setup}). By
Propositions~\ref{lem:finite-switching} and~\ref{lem:normality} it is a
competitive normal walk in the compact core, and
Propositions~\ref{prop:reverse}--\ref{prop:terminal} identify its
trajectory with the four-arc octagon. Hence the least density is
$\Ao/\sqrt{12}=\delta_{\rm oct}$. For any disk attaining it, restart the
normalized frame at a switch $t_*$. Proposition~\ref{prop:terminal}
identifies its four arcs after a cyclic relabeling by some integer $r$, so
\[
  g(t_*+t)=g(t_*)R^r g_{\rm oct}(t)R^{-r}.
\]
The endpoint relation extends this equality to every period. Applying it to
$\mathbf s_0^*$ takes the octagon contact with label $-r$ onto the boundary
of the normalized disk. That label shifts time by $-rt_f$. Taking convex
hulls and undoing the normalization yields an affine image of $K_{\rm oct}$.
Conversely an
invertible affine map preserves lattice packing density, since its linear
part multiplies the area and the lattice covolume by the same factor.
Fejes T\'oth's theorem identifies this density with $\delta(K)$.
\end{proof}
\section{Finite switching}\label{app:reduction}

We first bound the area without a switching hypothesis; this rules out
the circular configuration at which the maximum principle cannot
distinguish the controls locally. The edge problem of PSP then gives
finitely many arcs. Normality is proved in Section~\ref{app:arc},
with the switch form.

\begin{proposition}[Finite switching]\label{lem:finite-switching}
The control of a global minimizer of area at most $\Ao$ is almost
everywhere a finite concatenation of vertex controls.
\end{proposition}

\subsection{An area bound before switching}

The elliptic sheet through \(-J\) consists of the matrices conjugate in
\(\SL\) to \(-d_1J\) for some \(d_1>0\).

\begin{lemma}[Elliptic area bound]\label{lem:casimir-budget}
Suppose an admissible period has a normal maximizing lift with frame
costate on the elliptic sheet through $-J$. Then $A\ge(d_1+3/2)\pi/3$.
In a competitive period, fix a time-independent $h\in\SL$ with $\Lambda_1(0)=-d_1hJh^{-1}$ and let $\theta$
be the polar angle of $h^{-1}g$. It advances by exactly $\pi/3$
and on every subinterval from $t_-$ to $t_+$ satisfies
\begin{equation}\label{eq:spectral-interval}
  (d_1+\tfrac32)\big(\theta(t_+)-\theta(t_-)\big)
          \le \int_{t_-}^{t_+}\alpha(X(t))\,dt.
\end{equation}
\end{lemma}
\begin{proof}
Choose a fixed $h\in\SL$ with $\Lambda_1(0)=-d_1hJh^{-1}$ and write
$g'=h^{-1}g$. Transport gives $\Lambda_1=-d_1(g')^{-1}Jg'$. Use $r,r'$
from Lemma~\ref{lem:reconstructed-area}.
At every state there is a comparison control that holds the state fixed and satisfies $P_{\mathbf u}=-X/2$. Indeed the
coefficients of $X=\Phi(x,y)$ in the basis $(Z_{\e_i})_{i=0}^2$ are
\[
  \frac1y,\qquad \frac{3(x+a_*)^2+3y^2}{4y},\qquad
  \frac{3(x-a_*)^2+3y^2}{4y}.
\]
Normalize them to sum to one. Then $Z_{\mathbf u}$ is proportional to $X$ and
$\tr(X^2)=-2$ gives the asserted $P_{\mathbf u}$. The state costate term vanishes
for this control by orthogonality. Its Hamiltonian is nonpositive,
so $2d_1 r'\le3r$.

Lemma~\ref{lem:reconstructed-area} now gives
\[
  0<\dot\theta\le\frac{2rr'}{r+r'}\le\frac{3r}{d_1+3/2}.
\]
Since $3r=\alpha(X)$, integration proves \eqref{eq:spectral-interval}.
The relation $g'(t_f)=g'(0)R$ adds $\pi/3$ to the polar angle modulo
$2\pi$: right multiplication by $R$ conjugates the positive polar factor
by $R^{-1}$ and rotates the orthogonal factor by $R$. The positive
advance is therefore at least $\pi/3$. In a competitive period it is less
than $2\pi/3$ by the interval estimate, hence exactly $\pi/3$.
\end{proof}
\subsection{One-sided edges and finite switching}

\begin{lemma}[One-sided edge restriction]\label{lem:one-sided-edge}
Suppose a maximizing lift avoids the configuration $X=J$ and
$L=\Lambda_R=0$. About any time, the control lies almost everywhere in
a fixed edge on each sufficiently small one-sided interval.
\end{lemma}
\begin{proof}
Fix a time $t_0$. A nonzero matrix $V$ orthogonal to $X(t_0)$ gives at
least two distinct vertex values $-\tr(VP_{\e_i})$ at that state. Equality
of all three values makes them zero by testing at $P_{\mathbf u}=-X/2$, which is a
convex combination of the three $P_{\e_i}$. These matrices span $\slR$,
so the vanishing values would give $V=0$. This observation shows that
when $\Lambda_R(t_0)\ne0$, one vertex is strictly below a competitor
on both sides of $t_0$ in a sufficiently small neighborhood.

When $\Lambda_R(t_0)=0$, its equation has the form
$\dot\Lambda_R=\mathcal L(t)\Lambda_R-[L,X]$ with $\mathcal L(t)$ a locally bounded linear map.
Use a subscript $0$ for evaluation at $t_0$. Integration first gives
\[
  \Lambda_R(t_0+\Delta t)=-\Delta t[L_0,X_0]+o(\Delta t).
\]
If the coefficient vanishes, $L_0$ commutes with $X_0$. The traceless
centralizer of $X_0$ is its span, and the zero Hamiltonian gives
$\tr(L_0X_0)=0$. Thus $L_0=0$ and nontriviality gives $k_0>0$.
At this point $\dot L_0=-\tfrac32 k_0[J,X_0]$. If $[J,X_0]=0$, then
$X_0=J$ on the state orbit, which the hypothesis excludes. Hence
$\dot L_0$ is a nonzero matrix orthogonal to $X_0$ and $[\dot L_0,X_0]\ne0$.
The second expansion is
\[
  \Lambda_R(t_0+\Delta t)=-\tfrac12 (\Delta t)^2[\dot L_0,X_0]+o((\Delta t)^2).
\]
Indeed $L(t_0+\Delta t)=\Delta t\dot L_0+o(\Delta t)$, $X$ is continuous, and the first
expansion gives $\mathcal L(t_0+\Delta t)\Lambda_R(t_0+\Delta t)=o(\Delta t)$.

The leading coefficient in either expansion is orthogonal to $X_0$.
The separation observation now gives a vertex below a competitor on
each side of $t_0$. In the first-order case the sign changes across
$t_0$, so the chosen edge can change as well. On each sufficiently
short closed half-interval the maximizing control therefore lies
almost everywhere in a fixed edge. This is the one-sided edge argument
in Schmutz's correction of PSP Theorem~8.3.1 \cite[Section~2]{schmutz}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{lem:finite-switching}]
Extend a Pontryagin lift by the offset return. If $X=J$ and
$L=\Lambda_R=0$ at some time, nontriviality gives $k_0>0$.
After normalization, $\Lambda_1=-\tfrac32J$ there. Its evolution stays
on the same elliptic sheet. Lemma~\ref{lem:casimir-budget} with $d_1=3/2$
gives $A\ge\pi$. Thus Lemma~\ref{lem:one-sided-edge} applies at every time.
Use the chart for the edge between $\e_1$ and $\e_2$, applying a cyclic
offset if necessary. On this edge $P_{\mathbf u}$ is upper triangular,
$\dot x=y$, and the tangent frame $gX$ satisfies $(gX)^{-1}\tfrac{d}{dt}(gX)=-2P_{\mathbf u}$.
If the interval starts at $(x_0,y_0)$ at time $t_0$, its tangent-frame
transfer $h=(g(t_0)X(t_0))^{-1}g(t)X(t)$ is upper triangular and obeys
\[
 h_{11}=y_0/y,\qquad
 \frac{h_{12}}y=-y_0\left(\int_{t_0}^t\frac{ds}{y(s)}
                         +\frac{x}{y^2}-\frac{x_0}{y_0^2}\right).
\]
Thus $x,y$ and the accumulated integral of $1/y$ fix the endpoint state
and frame. A cheaper competitor with these data would splice into the
original motion. On a sufficiently short interval all edge competitors
with these data stay inside the open triangle: their $x$ increases and the
two vertex controls bound $d(\log y)/dx$ between $-1/(a_*-x)$ and
$1/(a_*+x)$. The segment therefore minimizes the PSP edge problem with
fixed endpoint data and free duration. PSP Theorem~8.1.4 gives a finite
concatenation of vertex controls there. Applying this on both sides
of each time and taking a finite subcover gives finitely many arcs.
\end{proof}

\subsection{Finite walks and their reflection}

Merge adjacent arcs of equal label, including across the cut in the
extended walk. There is a genuine switch because the label offset at
the return is one. Restart at a switch at time $t_*$, with frame
$g(t_*)^{-1}g(t_*+t)$ and state $X(t_*+t)$. The cost, closing conditions and
lift are preserved. The resulting walk satisfies \eqref{eq:walk-twist}.

We will also use reflection together with time reversal. For
$D\coloneqq\operatorname{diag}(1,-1)$, this sends the state and both costates to
$-D X(t_f-t)D$ and $-D\Lambda_j(t_f-t)D$ for $j\in\{1,R\}$. The frame becomes
$D R^{-1}g(t_f-t)D$. The control label is reflected, interchanging $1$ and
$2$. Substitution into the equations proves that the area, the core
condition, and normality are preserved. The order of the signs is reversed
and each sign keeps its value. Active margins are carried along with the
visits. This is the symmetry used to choose the smaller neighbor on the
right of a least-margin visit.

\section{Normality and the switch form}\label{app:arc}

To decide whether a finite vertex period admits a normal lift, we express
the first variation of area through its straight edges. Arc evolution
gives their tangent vectors. The conserved frame momentum pairs these
vectors in a single quadratic form, and the maximum principle relates
its values to the changes of area at a switch.

\begin{proposition}[Normality]\label{lem:normality}
Every Pontryagin lift of a finite vertex period has positive area multiplier and can be normalized to $k_0=1$.
\end{proposition}

\subsection{Evolution of the margins}

\begin{lemma}[Evolution on a vertex arc]\label{lem:arc}
On a vertex arc the active margin stays fixed. Each of the two sums
of the active margin and a neighboring margin is multiplied by the
position parameter or its reciprocal, according to the cyclic order
of the labels.
\end{lemma}
\begin{proof}
At the start of an arc with control \(i\), write \(a,b,c\) for the margins
to sides \(i,i+1,i-1\), in that order. At position parameter \(q\) the
margins are
\begin{equation}\label{eq:arc-update}
                     a,\qquad (a+b)q-a,\qquad (a+c)/q-a .
\end{equation}

The trace pairing makes \(p_i(X)\) constant on its own arc. Thus
\(P_i=-\sqrt3 Z_{\e_i}/a\) is constant. With the time origin at the start
of the arc, \(X(t)=e^{tP_i}X(0)e^{-tP_i}\). The bracket acts on \(p_i+p_{i\pm1}\)
by the scalars \(\pm2/a\), proving \eqref{eq:arc-update}. \end{proof}

\subsection{Arc factors and area contributions}

Write \(\tau_k\coloneqq p[k]+p[k+1]\) for the sum of the two active margins at
the outgoing switch of visit \(k\). At that switch the unused margin is
\((4-p[k]p[k+1])/\tau_k\). Its positivity gives \(p[k]p[k+1]<4\).
For the arc formulas put \(\mu_k\coloneqq p[k]^2+4\).

\begin{lemma}[Arc factors and the area sum]\label{lem:signed-area}
The factor on visit \(k\) is determined by its incident switch signs and
the three successive active margins:
\begin{equation}\label{eq:arc-factors}
\begin{array}{c|cccc}
(\epsilon_{k-1},\epsilon_k)&++&--&-+&+-\\ \hline
q_k&\tau_{k-1}\tau_k/\mu_k&\mu_k/(\tau_{k-1}\tau_k)&
\tau_k/\tau_{k-1}&\tau_{k-1}/\tau_k.
\end{array}
\end{equation}
The area of a period is
\[
 A=\sum_{k=0}^{N-1}\epsilon_k \Amar(p[k],p[k+1]),
\]
where the symmetric margin area function \(\Amar\) is defined by
\begin{equation}\label{eq:signed-action}
 \frac4{\sqrt3}\Amar(a,b)= 3ab-4-(a^2+b^2)\log(a+b)
          +\tfrac12 a^2\log(a^2+4)+\tfrac12 b^2\log(b^2+4).
\end{equation}
Thus $A_k$ belongs to visit $k$, while $\epsilon_k\Amar(p[k],p[k+1])$ belongs to its outgoing switch.
\end{lemma}
\begin{proof}
Read the incoming and outgoing active margins in \eqref{eq:arc-update}.
At either switch the sum of the unused margin and the margin of the
current visit is \(\mu_k\) divided by the sum of the two active margins.
This gives the four entries in \eqref{eq:arc-factors}. In particular,
at a turn, \(q_k>1\) forces the outer active margins to be unequal.

For an arc starting with margins \(a,b,c\) as in Lemma~\ref{lem:arc},
integrate \(\alpha(X)\) using \(dt=(a/2)\,dq/q\). Its arc area contribution
from the start to position parameter \(q\) equals
\begin{equation}\label{eq:arc-area}
 \frac{\sqrt3}{4}a\big((a+b)(q-1)+(a+c)(1-q^{-1})-a\log q\big).
\end{equation}
In units of \(\sqrt3/4\), the arc area contribution splits into an incoming
and an outgoing contribution of sign \(\epsilon_{k-1}\) and
\(\epsilon_k\), respectively. The contribution for active margin \(a\)
and neighboring margin \(b\), before attaching its sign, is
\(a[b-(4-ab)/(a+b)]-a^2\log(a+b)+(a^2/2)\log(a^2+4)\), by
\eqref{eq:arc-area} and \eqref{eq:arc-factors}. At each switch the sum
of the two contributions is \(4\epsilon_k\Amar(p[k],p[k+1])/\sqrt3\).
\end{proof}

\subsection{The tangent frame and the edges of the disk}

\begin{lemma}[Tangent transport and closure]\label{lem:tangent}
Let \(g(t)X(t)\) be the tangent frame. At time \(t\) in
visit \(k\),
\[
 g(t)X(t)=g(t_k)X(t_k)h_{i_k}(q(t)),\qquad
 h_i(q)\coloneqq\tfrac12(q+q^{-1})I+
                   \tfrac{\sqrt3}{2}(q-q^{-1})Z_{\e_i}.
\]
For a period of \(N\) visits starting at \(t_0=0\), the endpoint
conditions imply
\(h_{i_0}(q_0)\cdots h_{i_{N-1}}(q_{N-1})=R\). Equivalently,
\begin{equation}\label{eq:closure}
 h_0(q_0)R^{-\epsilon_0}\,h_0(q_1)R^{-\epsilon_1}\cdots
 h_0(q_{N-1})R^{-\epsilon_{N-1}}=R^{1-\signedcount}.
\end{equation}
\end{lemma}
We use the closure equation for the mixed family in Remark~\ref{rem:mixed-family}
and for the four-arc classification in Lemma~\ref{lem:four-arc-closure}.
\begin{proof}
Let \(D(t)\coloneqq g(t)X(t)\).
On the arc,
\(D^{-1}\dot D=X+X^{-1}P_iX-P_i=-2P_i\), since \(X^{-1}=-X\)
and \(\pair{X}{P_i}=1\). The eigenvalues of \(-2P_i\) are
\(\pm2/p_i(X)\). Exponentiating gives \(h_i(q)\), using
\(Z_{\e_i}^2=I/3\). The endpoint conditions give \(D(t_f)=D(0)R\).
Next \(R^{-1}Z_{\e_i}R=Z_{\e_{i+1}}\), so
Choose integer representatives for the labels, starting with $i_0$ and
setting $i_{k+1}=i_k+\epsilon_k$. Then
$h_{i_k}(q)=R^{-i_k}h_0(q)R^{i_k}$. The product of these
matrices is the left side of \eqref{eq:closure} multiplied by
\(R^{-i_0}\) on the left and by \(R^{i_0+\signedcount}\) on the
right. The right side of \eqref{eq:closure} is \(\pm I\), because
\(\signedcount\equiv1\) mod~3 and \(R^3=-I\). For calculations we conjugate by
\(D_0\coloneqq\left(\begin{smallmatrix}\sqrt3&1\\\sqrt3&-1\end{smallmatrix}\right)\)
and denote the conjugated matrices by primes:
\begin{equation}\label{eq:tangent-triangular}
 h'_0(q)=\begin{pmatrix}q&0\\0&q^{-1}\end{pmatrix},\qquad
 R'=\begin{pmatrix}0&1\\-1&1\end{pmatrix}.
\end{equation}
\end{proof}

The vectors \(\mathbf s^*_{1-i}\) and \(\mathbf s^*_{2-i}\) are eigenvectors
of \(Z_{\e_i}\), hence of \(h_i(q)\), with eigenvalues \(q\) and \(q^{-1}\).
The contact \(g\mathbf s_r^*\) has velocity \(gX\mathbf s_r^*\). So during a
visit with label \(i\) the contacts with \(r\not\equiv-i\) mod~3 move along
straight lines, and only the two opposite contacts
\(\pm g\mathbf s^*_{-i}\) bend. The boundary of the disk therefore consists
of straight \emph{edges} and curved arcs, with a pair of opposite arcs
for each visit (Figure~\ref{fig:edges}). At the switch from visit $k$ to
visit $k+1$, one pair of opposite contacts moves on the same two supporting
lines through both visits. When we choose one of those contacts, its
straight boundary segment is the \emph{edge of the switch}. At a turn the
incoming and outgoing switches share this pair of boundary edges.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.5,font=\small,line cap=round,line join=round]
  \filldraw[fill=walkPale!75,draw=black,thick] (-28.68:1.0420)
    \foreach \a in {0,45,...,315} {
      -- (\a-28.68:1.0420) -- (\a-27.08:1.0496) -- (\a-25.53:1.0550)
      -- (\a-24.01:1.0583) -- (\a-22.50:1.0594) -- (\a-20.99:1.0583)
      -- (\a-19.47:1.0550) -- (\a-17.92:1.0496) -- (\a-16.32:1.0420) }
    -- cycle;
  \draw[walkBlue,thick] (1,.683) -- (-.155,1.259) -- (-1,.414)
     -- (-1,-.683) -- (.155,-1.259) -- (1,-.414) -- cycle;
  \fill (0,0) circle (.018);
  \draw[walkBlue,densely dashed] (1,-.414) -- (1.24,-.174);
  \draw[-{Stealth[length=1.5mm]}] ($(1,-.414)+(45:.2)$)
     arc[start angle=45,end angle=90,radius=.2];
  \node at (1.3,-.1) {$\varphi_k$};
  \foreach \point in {(1,.1345),(-1,-.1345),(.5777,-.8365),(-.5777,.8365)}
    \fill[walkBlue] \point circle (.04);
  \foreach \point in {(.4223,.971),(-.4223,-.971)}
    \fill[walkRust] \point circle (.04);
  \node[anchor=west] at (1.75,.55) {edge of switch $k-1$, contact $g\mathbf s^*_{2-i}$};
  \node[anchor=west] at (1.75,-.75) {edge of switch $k$, contact $g\mathbf s^*_{1-i}$};
  \draw[black!55] (1.73,.55) -- (1.04,.2);
  \draw[black!55] (1.73,-.75) -- (.64,-.82);
  \node[anchor=east,walkRust] at (-1.55,.95) {contacts $\pm g\mathbf s^*_{-i}$ on curved arcs};
  \node[anchor=east,walkBlue] at (-1.55,-.45) {critical hexagon during visit $k$};
  \draw[black!55] (-1.53,.95) -- (-.47,.99);
\end{tikzpicture}
\caption{The smoothed octagon, drawn regular, during a visit \(k\) with
label \(i\) and two forward switches. The angle \(\varphi_k\) is used in
Section~\ref{app:budget}.}
\label{fig:edges}
\end{figure}

\subsection{The switch form}

\begin{lemma}[Switch form]\label{lem:switch-form}
Fix a Pontryagin lift of a finite vertex period. There is a real
symmetric \(2\times2\) matrix \(S\) and a vector
\(\mathbf y_k\in\mathbb R^2\) for the outgoing switch of each visit \(k\).
In the basis specified below, $\mathbf y_k$ is the signed normalized velocity of a contact along that straight boundary edge.
The vectors satisfy \(\mathbf y_{k+N}=\pm\mathbf y_k\) with one common
sign. For visit indices \(i,j\), define
\[
 \sigma_{i,j}\coloneqq\mathbf y_i^t S\mathbf y_j,\qquad
 \sigma_k\coloneqq \sigma_{k,k}.
\]
These pairings are independent of the period cut when compared at
the same switches of the extended walk. The matrix satisfies
\(12\det S=d\).
If visit \(k\) is a turn, \(\mathbf y_{k-1}=-\mathbf y_k\). When both switches at visit \(k\) have
the same sign, \(\det(\mathbf y_{k-1},\mathbf y_k)=\epsilon_k/\mu_k\), so
\begin{equation}\label{eq:gram}
                   \sigma_{k-1}\sigma_k-\sigma_{k-1,k}^2=\frac{\det S}{\mu_k^2}.
\end{equation}
If \(k<k'\) are not turns and every intervening visit is a turn (there may be none), then
\begin{equation}\label{eq:edge-relation}
 \mu_k\,\mathbf y_{k-1}+\mu_{k'}\,\mathbf y_{k'}
  =\bigl(\tau_k^2-\tau_{k+1}^2+\cdots\pm\tau_{k'-1}^2\bigr)\,\mathbf y_k .
\end{equation}
\end{lemma}
\begin{proof}
The matrix \(\Lambda\coloneqq g\Lambda_1g^{-1}\) does not depend on time:
its derivative is \(g([X,\Lambda_1]+\dot\Lambda_1)g^{-1}\), which vanishes
by \eqref{eq:costates}. It is the conserved momentum of the frame, and
\(\Lambda=\Lambda_1(0)\). Since \(\Lambda\) is traceless,
\(\det(\Lambda\mathbf u,\mathbf v)\) is a symmetric bilinear form on the
plane of the disk, the \emph{momentum form}. Its determinant in the
standard basis is \(d\). Let \(S\) be its matrix in the basis
\(\mathbf s_1^*/\sqrt3,\ \mathbf s_0^*/\sqrt3\), whose determinant is
\(-1/\sqrt{12}\). Then \(12\det S=d\). The vectors \(\mathbf y_k\) are
given in the coordinates of this basis, in which determinants are
\(-\sqrt{12}\) times the standard ones.

For a contact \(\mathbf c=g\mathbf s_r^*\), the standard determinant of
\(\mathbf c\) and \(\dot{\mathbf c}\) is
\(\det(\mathbf s_r^*,X\mathbf s_r^*)\). This is \(\tfrac{\sqrt3}4\) times
the sum of the two margins \(p_i(X)\) with \(i\not\equiv-r\) mod~3: for
\(r=0\) both are the lower left entry of \(X\), and the general case
follows by conjugation with \(R^r\). The \emph{edge vector}
\(\dot{\mathbf c}/(4\det(\mathbf c,\dot{\mathbf c}))\) of the contact is
constant while the contact moves on a line, since the velocity and the
determinant are then both proportional to the speed.

Choose an integer $r_0$ representing one of the two contact labels
modulo six on the straight edges at the outgoing switch of visit $0$.
Take $r_k=r_{k-1}$ when visit $k$ is a turn and $r_k=r_{k-1}-\epsilon_k$
otherwise. This selects a contact at each outgoing switch: for three labels
$i-\epsilon_k,i,i+\epsilon_k$, the incoming and outgoing straight-edge
labels are $-i-\epsilon_k$ and $-i+\epsilon_k$ modulo three.
Define $\mathbf y_k$ to be $\epsilon_k$ times the edge vector of
$g\mathbf s^*_{r_k}$. If $k$ is a turn, $\mathbf y_{k-1}=-\mathbf y_k$.
Otherwise the labels $r_{k-1}=r_k+\epsilon_k$ and $r_k$ select contacts
on the two straight lines during visit $k$. The
standard determinant of their velocities is
\(\det(\mathbf s^*_{r_k+\epsilon_k},\mathbf s^*_{r_k})=-\epsilon_k\sqrt3/2\),
and their sums of margins have the product
\((p_i+p_{i+1})(p_i+p_{i-1})=\mu_k\) by the margin quadric. So
\(\det(\mathbf y_{k-1},\mathbf y_k)=\epsilon_k/\mu_k\), and
\eqref{eq:gram} follows from
\((\mathbf u^tS\mathbf u)(\mathbf v^tS\mathbf v)-(\mathbf u^tS\mathbf v)^2
=\det S\,\det(\mathbf u,\mathbf v)^2\).

Since \(\tfrac12(\epsilon_{k-1}+\epsilon_k)\) is \(\epsilon_k\) at a visit
that is not a turn and zero at a turn, \(r_{k+N}=r_k-\signedcount\). By
\(g(t+t_f)X(t+t_f)=g(t)X(t)R\), the velocity of the contact labeled \(r_k-\signedcount\) at
\(t+t_f\) is \(R^{1-\signedcount}=\pm I\) applied to that of contact \(r_k\) at \(t\).
Hence \(\mathbf y_{k+N}=\pm\mathbf y_k\). Restarting the period at a switch
at time \(t_*\) replaces \(g\) by \(g(t_*)^{-1}g\) and transforms the
momentum form and the edge vectors accordingly, and another choice of
\(r_0\) changes all \(\mathbf y_k\) by one sign. The pairings do not change.

For \eqref{eq:edge-relation}, note that
\(\mathbf s^*_{r-1}+\mathbf s^*_{r+1}=\mathbf s^*_r\). So the velocities of
the contacts with labels \(r\pm1\) add up to that with label \(r\), and a velocity is
\(\sqrt3\) times the sum of margins times the edge vector. At the time of
a switch \(j\), the straight-edge contact labeled \(r\) has margin sum \(\tau_j\). The
one of \(r\pm1\) that bends under \(i_{j+1}\) has the sum
\(\mu_j/\tau_j\), and the other, which bends under \(i_j\), has the sum
\(\mu_{j+1}/\tau_j\), by the margin quadric. Hence
\begin{equation}\label{eq:hexagon}
 \mu_j\,\mathbf v_j+\mu_{j+1}\mathbf v_{j+1}=\tau_j^2\,\mathbf e ,
\end{equation}
where \(\mathbf e\) is the edge vector of contact \(r\), and
\(\mathbf v_j\) and \(\mathbf v_{j+1}\) are the edge vectors of the
contacts with labels \(r\pm1\) that are on lines during visit \(j\) and during
visit \(j+1\). Take the two visits $k<k'$ in the statement.
The outgoing switches of visits \(k,\dots,k'-1\) join the same two labels, so
the common label $r=r_k$ selects the same straight-edge contact at each switch and
\(\mathbf e=\epsilon_k\mathbf y_k\). The alternating sum of
\eqref{eq:hexagon} over these switches is
\(\mu_k\mathbf v_k+(-1)^{k'-k-1}\mu_{k'}\mathbf v_{k'}
=(\tau_k^2-\tau_{k+1}^2+\cdots\pm\tau_{k'-1}^2)\,\mathbf e\). Here
\(\mathbf v_k\) and \(\mathbf v_{k'}\) belong to the contacts
\(r_{k-1}=r+\epsilon_k\) and \(r_{k'}=r-\epsilon_{k'}\), so
\(\mathbf v_k=\epsilon_k\mathbf y_{k-1}\) and
\(\mathbf v_{k'}=\epsilon_{k'}\mathbf y_{k'}\), and
\(\epsilon_{k'}=(-1)^{k'-k-1}\epsilon_k\) because the signs alternate at
turns. This is \eqref{eq:edge-relation}.
\end{proof}

\subsection{The multiplier rule}

There are two useful variations of a walk. Varying its active margins
preserves the sequence of controls and yields the multiplier rule below.
Inserting a visit of initially zero duration tests the Hamiltonian of an
unused control. This gives the inequalities of Lemma~\ref{lem:secant}.

\begin{lemma}[Multiplier rule]\label{lem:multiplier}
Fix a Pontryagin lift of a finite vertex period, with area multiplier
$k_0$. For every smooth variation of the active margins with fixed
control sequence, the first variations at $\lambda=0$ satisfy
\begin{equation}\label{eq:first-variation}
 k_0\,\partial_\lambda A=2\sqrt3\sum_{k=0}^{N-1}\epsilon_k
   \bigl(\sigma_k\,\partial_\lambda(\tau_k^2)-2\sigma_{k-1,k}\,\partial_\lambda\mu_k\bigr),
\end{equation}
where the pairings are those of the period and the term with $\partial_\lambda\mu_k$ is
omitted when visit $k$ is a turn.
The right side equals
$\pair{\Lambda_1(0)}{\partial_\lambda g(t_f)\,R^{-1}}$, for the final frame $g(t_f)$ of the
motion with the given margins. For a normal lift this makes the period a critical point of the
area under the condition $g(t_f)=R$, with the switch form as multiplier.
\end{lemma}
\begin{proof}
For margins near those of the period, start at $g(0)=I$ and at the state
whose margins for the labels $i_{-1}$ and $i_0$ are $p[N-1]$ and $p[0]$,
and follow each control $i_k$ until the margin of $i_{k+1}$ equals
$p[k+1]$, with $p[N]\coloneqq p[0]$. By Lemma~\ref{lem:arc} this motion
depends smoothly on the margins. It satisfies the state return, since its
final margins for the labels $i_{N-1}$ and $i_0+1$ are again $p[N-1]$ and
$p[0]$. Lemmas~\ref{lem:signed-area} and~\ref{lem:tangent} apply to it, but
its final frame $g(t_f)$ need not be $R$.

The costate equations \eqref{eq:costates} are adjoint to the linearized motion. Take a smooth family parametrized by \(\lambda\), and write
\(\partial_\lambda\) for its derivative at \(\lambda=0\). For solutions of the
differential equations in \eqref{eq:problem} with a common control,
write $\partial_\lambda X=[X,W]$ with $\pair{W}{X}=0$. Then
\begin{equation}\label{eq:adjoint}
 \frac{d}{dt}\bigl(\pair{\Lambda_1}{g^{-1}\partial_\lambda g}
     +\pair{\Lambda_R}{W}\bigr)=k_0\,\partial_\lambda\alpha(X).
\end{equation}
Indeed $(g^{-1}\partial_\lambda g)\dot{}=[g^{-1}\partial_\lambda g,X]+\partial_\lambda X$, so the first
term has derivative $\pair{\Lambda_1}{\partial_\lambda X}$. Differentiating
$\partial_\lambda X=[X,W]$ gives $\dot W=[P_{\mathbf u},W]+\pair{P_{\mathbf u}}{\partial_\lambda X}P_{\mathbf u}$ modulo $X$,
and then \eqref{eq:costates} gives the derivative $-\pair{L}{\partial_\lambda X}$ of
the second term. The sum is
$-\tfrac32k_0\pair{J}{\partial_\lambda X}=k_0\,\partial_\lambda\alpha(X)$.
Take the derivative at \(\lambda=0\) along a smooth family with the
same sequence of vertex controls and variable durations \(\Delta t_k\).
Use the costates of the given period. With $W$ as in \eqref{eq:adjoint},
$\pair{\Lambda_1}{g^{-1}\partial_\lambda  g}+\pair{\Lambda_R}{W}$ grows over a visit of
fixed duration by $k_0$ times the variation of its area. Lengthening the
visit by $\partial_\lambda (\Delta t_k)$ adds $\partial_\lambda (\Delta t_k)$ times the velocity to its endpoint
and $\alpha\,\partial_\lambda (\Delta t_k)$ to its area. For the velocity, $W=-P_{\mathbf u}-X/2$ and the
expression is
$\pair{\Lambda_1}{X}-\pair{\Lambda_R}{P_{\mathbf u}}=\mathcal H_{\mathbf u}+k_0\alpha$. Adding
over the visits,
\begin{equation}\label{eq:multiplier}
 k_0\,\partial_\lambda  A=\Bigl[\pair{\Lambda_1}{g^{-1}\partial_\lambda  g}
     +\pair{\Lambda_R}{W}\Bigr]_0^{t_f}-\sum_k\mathcal H^{(k)}\,\partial_\lambda (\Delta t_k) ,
\end{equation}
where $\mathcal H^{(k)}$ is the Hamiltonian of the $k$-th control at the
end of its visit. Durations may vanish at the motion considered. For the
family of the first paragraph, $\mathcal H^{(k)}=0$ at the period,
$\partial_\lambda  g(0)=0$, and the state terms cancel because $\partial_\lambda  X$ and
$\Lambda_R$ have the same twist at the return.
Since $g(t_f)=R$ and $\Lambda_1(t_f)=R^{-1}\Lambda_1(0)R$ at the period,
$k_0\,\partial_\lambda  A=\pair{\Lambda}{\partial_\lambda  g(t_f)\,R^{-1}}$ with the momentum
$\Lambda=\Lambda_1(0)$.

By Lemma~\ref{lem:tangent} and the state return,
$g(t_f)=X(0)\,\Pi\,R^{-1}X(0)^{-1}R$, where $\Pi$ is the product
$h_{i_0}(q_0)\cdots h_{i_{N-1}}(q_{N-1})$, which is $R$ at the period.
Since $h_i(q)=\exp(\sqrt3\log q\,Z_{\e_i})$, the variation of $X(0)$
cancels and
\[
 \partial_\lambda  g(t_f)\,R^{-1}
 =\sqrt3\sum_k\partial_\lambda (\log q_k)\,D_kZ_{\e_{i_k}}D_k^{-1},\qquad
 D_k\coloneqq g(t_k)X(t_k).
\]
Put $m_k\coloneqq\pair{\Lambda}{D_kZ_{\e_{i_k}}D_k^{-1}}$. The velocities
$\mathbf u,\mathbf v$ at $t_k$ of the contacts $1-i_k$ and $2-i_k$ are
eigenvectors of $D_kZ_{\e_{i_k}}D_k^{-1}$ with eigenvalues $\pm1/\sqrt3$,
and their standard determinant is $\sqrt3/2$, so
$m_k=\tfrac43\det(\Lambda\mathbf u,\mathbf v)$, also with the velocities at
any other time of the visit. In terms of the edge
vectors of the proof of Lemma~\ref{lem:switch-form},
$m_k=4\mu_k\sigma_{k-1,k}$ if visit $k$ is not a turn. At every switch
$m_k+m_{k+1}=\tfrac43\det(\Lambda\mathbf c,\mathbf c)=4\tau_k^2\sigma_k$,
where $\mathbf c$ is the velocity of a contact of the switch, because the
velocities of the other two contacts add up to $\mathbf c$. Finally
$\log q_k=\epsilon_{k-1}\log\tau_{k-1}+\epsilon_k\log\tau_k
 -\tfrac12(\epsilon_{k-1}+\epsilon_k)\log\mu_k$ by \eqref{eq:arc-factors}.
So
\[
 k_0\,\partial_\lambda  A=\sqrt3\sum_km_k\,\partial_\lambda (\log q_k)
 =\sqrt3\sum_k\epsilon_k\bigl(4\tau_k^2\sigma_k\,\partial_\lambda (\log\tau_k)
     -4\mu_k\sigma_{k-1,k}\,\partial_\lambda (\log\mu_k)\bigr),
\]
with the last term omitted at turns. This is \eqref{eq:first-variation}.
\end{proof}

\subsection{The secant relation}

For visit $k$ put
\begin{equation}\label{eq:shares}
 \rho_k^-\coloneqq\frac{p[k]}{\tau_{k-1}},\qquad
 \rho_k^+\coloneqq\frac{p[k]}{\tau_k},\qquad
 \gamma_k\coloneqq\frac{p[k]^2}{\mu_k},
\end{equation}
the shares of the active margin in the incoming and outgoing sums, and
its scale. By \eqref{eq:arc-factors},
$\gamma_k/(\rho_k^-\rho_k^+)=q_k^{\epsilon_k}$ at a visit whose two switches
have the same sign. Both shares at a switch are positive and
$\rho_k^++\rho_{k+1}^-=1$.

For positive margins $a,y$ define
\[
 f_a(y)=1-\frac{ay}{(a+y)^2}
       =\frac34+\left(\frac{y-a}{2(y+a)}\right)^2 .
\]
We use angle brackets for the interval mean, with its continuous extension to the diagonal.
\begin{equation}\label{eq:secant}
 \mean{a}{b}{c}=\frac1{c-b}\int_b^c f_a(y)\,dy,\qquad
 \mean{a}{b}{b}=f_a(b).
\end{equation}
For an arc it is convenient to express the same mean in its share and factor:
\begin{equation}\label{eq:mixed-floor}
 \mean{a}{\tau-a}{\tau/q-a}=\arcmean(\rho,q)
 =1+\rho^2q-\frac{\rho q\log q}{q-1},\qquad
 \rho=a/\tau,\quad \arcmean(\rho,1)=1-\rho+\rho^2 .
\end{equation}
Write \(\partial_1\Amar\) for the derivative in its first argument.
Direct differentiation of \eqref{eq:signed-action} and integration in
the second argument give
\begin{equation}\label{eq:area-secant}
 \partial_1\Amar(a,c)-\partial_1\Amar(a,b)
       =\tfrac{\sqrt3}{2}(c-b)\mean{a}{b}{c}.
\end{equation}
\begin{lemma}[Secant relation]\label{lem:secant}
For a normal vertex period the interval means control the switch form as follows.
\begin{enumerate}
\item[\textup{(a)}] \emph{Switch bound.} With
\begin{equation}\label{eq:switch-floor}
 \sigma^*_k\coloneqq
 \frac{p[k]^2+p[k]p[k+1]+p[k+1]^2}{8\tau_k^2}\ge\frac3{32},
\end{equation}
$\sigma_k\ge\sigma^*_k$ at a forward switch and $\sigma_k\le\sigma^*_k$ at a
reverse switch.
\item[\textup{(b)}] \emph{Turns.} At a turn visit $k$,
\(8\sigma_{k-1}=8\sigma_k=\mean{p[k]}{p[k-1]}{p[k+1]}\ge\tfrac34\).
\item[\textup{(c)}] \emph{Arc bound.} At a visit $k$ with two forward
switches,
\begin{equation}\label{eq:forward-missing-control}
 8\sigma_{k-1}\ge \arcmean(\rho_k^-,q_k)\ge\tfrac34,\qquad 8\sigma_k\ge \arcmean(\rho_k^+,q_k)\ge\tfrac34 ;
\end{equation}
the right sides are the interval means from the neighboring active margin
to the unused margin at the far switch of the visit.
\end{enumerate}
\end{lemma}
The proof shows that $\widehat\chi_j$ is the first-order cost of inserting
a visit of the control $j$. In \textup{(a)}, $8\sigma_k^*$ is twelve times
the squared length of the edge vector of switch $k$ in the Euclidean
structure in which the hexagon at time $t_{k+1}$ is regular. So the switch
bound compares the momentum form with $3/2$ times this structure, along the
edge.
\begin{proof}
We first derive the identity for an arbitrary lift, including an abnormal
one. Fix a Pontryagin lift with area multiplier $k_0$, and let visit $k$ be
entered by a switch of sign $\epsilon=\epsilon_{k-1}$ from the label
$j=i_{k-1}$. At position parameter $q\in(1,q_k]$ of visit $k$ the margin of
label $j$ is $s(q)=\tau_{k-1}q^{-\epsilon}-p[k]$, and the weighted vertex value satisfies
\begin{equation}\label{eq:master}
 \widehat\chi_j=-\epsilon\,c\,\bigl(8\sigma_{k-1}-k_0\mean{p[k]}{p[k-1]}{s(q)}\bigr),
 \qquad c\coloneqq\sqrt3\,\tau_{k-1}^2(q-1)q^{-(1+3\epsilon)/2}>0 .
\end{equation}
Symmetrically, if visit $k$ is left by a switch of sign
$\epsilon=\epsilon_k$ to the label $j=i_{k+1}$, then at the point of
visit $k$ from which the remaining factor is $q$ the margin of $j$ is
$s(q)=\tau_kq^{-\epsilon}-p[k]$, and \eqref{eq:master} holds with
$\sigma_k$, $p[k+1]$, $\tau_k$ in place of $\sigma_{k-1}$, $p[k-1]$, $\tau_{k-1}$.

We treat the entry version. The exit version is the same with the two
parts of the visit exchanged. Put $s\coloneqq s(q)$, which is the margin of
$j$ at the time $t_*$ of position parameter $q$, by \eqref{eq:arc-update}.
Insert a visit of label $j$ at $t_*$: consider the motions with the state
return in which the label of visit $k$ is replaced by the three labels
$i_k,j,i_k$, with active margins $a,s,b$, and the other margins are those
of the period. The period is the member $a=b=p[k]$, in which the new visit
has duration zero. In general its duration is
$\Delta t_{\rm ins}=\epsilon\,\tfrac s2\log\frac{s+b}{a+s}$ by \eqref{eq:arc-factors}, where
a negative value means that the control is followed backward. The three
switches between $j$ and $i_k$ have the signs $\epsilon,-\epsilon,\epsilon$,
the edge of switch $k-1$, and the switch vectors
$\mathbf y_{k-1},-\mathbf y_{k-1},\mathbf y_{k-1}$. The first part of visit
$k$ and the new visit are turns.

The proof of Lemma~\ref{lem:multiplier} applies to this family, with the
term $-\mathcal H\,\partial_\lambda(\Delta t_{\rm ins})$ in \eqref{eq:multiplier} for the new visit,
where $\mathcal H=\widehat\chi_j/s$ is the Hamiltonian of the control $j$
at $t_*$. Take $\partial_\lambda  b=1$ and $\partial_\lambda  a=0$. Compared with the coefficient
of $\partial_\lambda p[k]$ in \eqref{eq:first-variation} for the period, the switch into
the second part of the visit has the margins $s,b$ in place of
$p[k-1],p[k]$, and $\partial(\Delta t_{\rm ins})/\partial b=\epsilon s/(2(p[k]+s))$. Hence
\[
 \epsilon k_0\bigl(\partial_1\Amar(p[k],s)-\partial_1\Amar(p[k],p[k-1])\bigr)
   +\frac{\epsilon\,\widehat\chi_j}{2(p[k]+s)}
  =4\sqrt3\,\epsilon\,\sigma_{k-1}\,(s-p[k-1]).
\]
By \eqref{eq:area-secant} this says
\(\widehat\chi_j=\sqrt3\,(p[k]+s)(s-p[k-1])
\bigl(8\sigma_{k-1}-k_0\mean{p[k]}{p[k-1]}{s}\bigr)\), which is
\eqref{eq:master} because $p[k]+s=\tau_{k-1}q^{-\epsilon}$.

(a) Let $q\to1$ in \eqref{eq:master} for the visit entered by the switch:
the interval mean tends to $1-p[k]p[k-1]/\tau_{k-1}^2=8\sigma^*_{k-1}$.
(b) At a turn the label $j$ is also the outgoing label, so
$\widehat\chi_j=0$ at $q=q_k$, where $s(q_k)=\tau_k-p[k]=p[k+1]$ by
\eqref{eq:arc-factors}; and $\sigma_k=\sigma_{k-1}$ since the switch vectors are
opposite. (c) Take $q=q_k$ in both versions, with $\epsilon=+1$, and use
\eqref{eq:mixed-floor}.
\end{proof}

\subsection{Stationarity at a visit}

\begin{lemma}[Stationarity]\label{lem:stationary}
If both switches at visit $k$ of a normal walk have sign $\epsilon_k$, then
\begin{equation}\label{eq:stationary}
 16\sigma_{k-1,k}=1+\rho_k^-+\rho_k^+-\gamma_k+\epsilon_k\log q_k
       -\frac{1-8\sigma_{k-1}}{\rho_k^-}-\frac{1-8\sigma_k}{\rho_k^+}.
\end{equation}
Define the comparison pairing by evaluating the right side at the individual
switch bounds:
\begin{equation}\label{eq:reverse-pairing-threshold}
 16\sigma^*_{k-1,k}=-1+2\rho_k^-+2\rho_k^+-\gamma_k+\epsilon_k\log q_k.
\end{equation}
Then $\sigma_{k-1,k}\ge\sigma^*_{k-1,k}$ at a visit with two forward switches and
$\sigma_{k-1,k}\le\sigma^*_{k-1,k}$ at a reverse center.
\end{lemma}
\begin{proof}
Subtracting the value at the two bounds gives the exact difference
\[
  2(\sigma_{k-1,k}-\sigma^*_{k-1,k})
   =\frac{\sigma_{k-1}-\sigma^*_{k-1}}{\rho_k^-}
    +\frac{\sigma_k-\sigma^*_k}{\rho_k^+}.
\]
The two switch inequalities of Lemma~\ref{lem:secant}(a) give the stated
signs. We derive the stationarity equation by varying just the active margin at this visit.
In margin coordinates stationarity takes the form
\begin{equation}\label{eq:mixed-centre-pairing}
 \begin{gathered}
 16p[k]\,\sigma_{k-1,k}=8\tau_{k-1}\sigma_{k-1}+8\tau_k\sigma_k
         -a_{\rm stat}(p[k-1],p[k],p[k+1]),\\
 a_{\rm stat}(b_-,b_0,b_+)
 \coloneqq \tfrac2{\sqrt3}\bigl(\partial_1\Amar(b_0,b_-)+\partial_1\Amar(b_0,b_+)\bigr).
 \end{gathered}
\end{equation}
For a lift with area multiplier $k_0$, \eqref{eq:mixed-centre-pairing}
holds with $k_0a_{\rm stat}$ in place of $a_{\rm stat}$.
By Lemma~\ref{lem:signed-area}, the coefficient of $\partial_\lambda p[k]$ on the left of
\eqref{eq:first-variation} is
$k_0\epsilon_k\bigl(\partial_1\Amar(p[k],p[k-1])+\partial_1\Amar(p[k],p[k+1])\bigr)$.
On the right it is
$2\sqrt3\,\epsilon_k\bigl(2\tau_{k-1}\sigma_{k-1}+2\tau_k\sigma_k
 -4p[k]\sigma_{k-1,k}\bigr)$. This is \eqref{eq:mixed-centre-pairing}. The
form \eqref{eq:stationary} follows from
$4\partial_1\Amar(a,b)/(\sqrt3 a)=2/\rho-1-2\rho+\gamma+\log\bigl((a^2+4)/(a+b)^2\bigr)$
with $\rho=a/(a+b)$ and $\gamma=a^2/(a^2+4)$, and from
\eqref{eq:arc-factors}. Since $8\sigma^*_{k-1}=\arcmean(\rho_k^-,1)$ and
$8\sigma^*_k=\arcmean(\rho_k^+,1)$, the value at the two bounds is $16\sigma^*_{k-1,k}$.
At a turn the same comparison of coefficients gives
Lemma~\ref{lem:secant}(b) once more, by \eqref{eq:area-secant}.
\end{proof}

\subsection{Excluding abnormal lifts}

\begin{lemma}[Signs of consecutive switch vectors]\label{lem:one-way}
If $\epsilon_k\sigma_{k-1,k}>0$ at every visit that is not a turn,
then $\det S>0$.
\end{lemma}
\begin{proof}
There is a visit that is not a turn. Otherwise $i_{k+2}=i_k$ for all
$k$, whereas the offset gives $i_{k+2N}\equiv i_k+2$ modulo three.
First suppose $\det S<0$. Choose a basis $\mathbf n_1,\mathbf n_2$ of null
vectors of $S$ with $\mathbf n_1^tS\mathbf n_2>0$ and
$\det(\mathbf n_1,\mathbf n_2)>0$, and write
$\mathbf y_k=x_k\mathbf n_1+z_k\mathbf n_2$. At a visit that is not a turn, the sign hypothesis and
$\epsilon_k\det(\mathbf y_{k-1},\mathbf y_k)>0$ read
\[
 \epsilon_k\,(x_{k-1}z_k+x_kz_{k-1})>0,\qquad
 \epsilon_k\,(x_{k-1}z_k-x_kz_{k-1})>0 ,
\]
so $|x_{k-1}z_k|>|x_kz_{k-1}|$. At a turn the two sides are equal, since
$\mathbf y_k=-\mathbf y_{k-1}$. Thus the ratio $|z_k|:|x_k|$ in
$[0,\infty]$ never decreases along the walk and increases at every visit
that is not a turn. This contradicts $\mathbf y_{k+N}=\pm\mathbf y_k$.

If $\det S=0$, the strict sign at one visit excludes the zero form.
A rank-one symmetric form is a limit of indefinite forms, made by
perturbing its zero eigenvalue with sign opposite to its other eigenvalue.
All the strict inequalities persist under a sufficiently small perturbation,
because there are only finitely many pairings in a period. The indefinite
case just proved excludes this possibility as well.
\end{proof}
\begin{proof}[Proof of Proposition~\ref{lem:normality}]
Suppose a lift has $k_0=0$. We shall obtain both $\det S<0$ and the sign condition of Lemma~\ref{lem:one-way}.

The momentum is not zero. Otherwise $L=0$, and at a switch the two
vanishing Hamiltonians and $\pair{\Lambda_R}{X}=0$ make $\Lambda_R$
orthogonal to $X$ and to the matrices $Z_{\e_i}$ of the two controls. These
three span $\slR$, because $X$ is a combination of all three $Z_{\e_i}$
with positive coefficients (proof of Lemma~\ref{lem:casimir-budget}). So
$\Lambda_R=0$ there and the lift would be zero. Thus $S\ne0$.

By \eqref{eq:master} with $k_0=0$,
$\epsilon_k\sigma_k\ge0$ at every switch. Let visit $k$ not be a turn, with
sign $\epsilon$. By Lemma~\ref{lem:stationary} with $k_0=0$,
$2p[k]\sigma_{k-1,k}=\tau_{k-1}\sigma_{k-1}+\tau_k\sigma_k$. So
$\epsilon\sigma_{k-1,k}\ge0$, and
$p[k]^2\sigma_{k-1,k}^2\ge\tau_{k-1}\tau_k\,\sigma_{k-1}\sigma_k
\ge p[k]^2\sigma_{k-1}\sigma_k$ by the inequality of the means. Equality
of the outer terms would force $\sigma_{k-1}\sigma_k=0$, because
$\tau_{k-1}\tau_k>p[k]^2$, then $\sigma_{k-1,k}=0$ and
$\sigma_{k-1}=\sigma_k=0$, hence $S=0$. So \eqref{eq:gram} gives
\begin{equation}\label{eq:one-way}
 \det S<0,\qquad
 \epsilon_k\sigma_{k-1,k}>0\quad\text{at every visit $k$ that is not a turn.}
\end{equation}
This contradicts Lemma~\ref{lem:one-way}. Thus $k_0>0$.
\end{proof}

\section{Reverse switches and positivity}
\label{app:reverse}

Proposition~\ref{prop:reverse} says that reverse switches come in pairs.
The turn at each end puts the smallest margin inside a reverse run.
Four successive arcs joined by reverse switches cannot have an interior
minimum. Together these facts force the run length and give the signs
needed for positivity of the form.
All arguments here use the maximum principle with \(k_0=1\) and apply to
every normal vertex period; windows may cross the period cut.

\subsection{Four arcs joined by reverse switches}

\begin{lemma}[A reverse window has no interior minimum]
\label{lem:reverse-four}
Number four consecutive visits \(0,1,2,3\), and suppose the three
switches between them are reverse. Neither \(p[1]\) nor \(p[2]\)
is a least margin among the four visits.
\end{lemma}

\begin{proof}
Reflection with time reversal (Section~\ref{app:reduction}) reverses the
order of the four visits and keeps the switch signs. So it suffices to
show that \(p[2]\le p[0]\) and \(p[2]\le p[3]\) cannot both hold. Write
\(\omega\) and \(\omega_0\) for the unused margins at \(t_2\) and \(t_1\),
and \(\tau\coloneqq\tau_1\). By the margin quadric at \(t_2\),
\(p[1]p[2]+\omega\tau=4\), \(\mu_1=\tau(p[1]+\omega)\) and
\(\mu_2=\tau(p[2]+\omega)\).

\emph{Eliminate the two cross pairings.} Pair the edge relation
\(\mu_1\mathbf y_0+\mu_2\mathbf y_2=\tau^2\mathbf y_1\) of
\eqref{eq:edge-relation} with \(\mathbf y_1\), and insert
\eqref{eq:mixed-centre-pairing} for the cross pairings at visits \(1\)
and \(2\). The result is
\begin{equation}\label{eq:reverse-three}
\begin{aligned}
 8\omega\tau^2\sigma_1&+8p[2](p[1]+\omega)\tau_0\,\sigma_0
     +8p[1](p[2]+\omega)\tau_2\,\sigma_2\\
 &=p[2](p[1]+\omega)\,a_{\rm stat}(p[0],p[1],p[2])
     +p[1](p[2]+\omega)\,a_{\rm stat}(p[1],p[2],p[3]).
\end{aligned}
\end{equation}
By \eqref{eq:arc-update}, during visit \(1\) the margin of the entry label
grows from \(p[0]\) to \(\omega\), and the margin of the exit label falls
from \(\omega_0\) to \(p[2]\). During visit \(2\) the margin of the exit
label falls from \(\omega\) to \(p[3]\). So \eqref{eq:master} at the far
ends of these visits gives
\[
 8\sigma_0\le\mean{p[1]}{p[0]}{\omega},\qquad
 8\sigma_1\le\mean{p[1]}{p[2]}{\omega_0},\qquad
 8\sigma_2\le\mean{p[2]}{p[3]}{\omega}.
\]

\emph{Express the area derivatives as interval means.} A direct computation from \eqref{eq:signed-action}
gives \((a^2+4)\bigl(\partial_1\Amar(a,b)+\partial_1\Amar(a,c)\bigr)=2\sqrt3(a+b+c)\) whenever
\(ab+bc+ca=4\); the logarithms cancel because \(a^2+4=(a+b)(a+c)\). With
the margins at $t_2$, the derivative difference \eqref{eq:area-secant}
then yields
\[
\begin{aligned}
 a_{\rm stat}(p[0],p[1],p[2])&=4(\tau+\omega)/\mu_1
                -(\omega-p[0])\mean{p[1]}{p[0]}{\omega},\\
 a_{\rm stat}(p[1],p[2],p[3])&=4(\tau+\omega)/\mu_2
                -(\omega-p[3])\mean{p[2]}{p[3]}{\omega}.
\end{aligned}
\]
The quadric also gives
\[
\begin{aligned}
 4(\tau+\omega)={}&\omega\tau^2 f_{p[1]}(p[2])
   +p[2](p[1]+\omega)^2 f_{p[1]}(\omega)\\
 &+p[1](p[2]+\omega)^2 f_{p[2]}(\omega).
\end{aligned}
\]
 Insert all this and the three bounds in
\eqref{eq:reverse-three}. The result is \(\Omega\le0\), where
\begin{align*}
 \Omega\coloneqq{}&p[2](p[1]+\omega)^2
      \bigl(f_{p[1]}(\omega)-\mean{p[1]}{p[0]}{\omega}\bigr)
   +\omega\tau^2\bigl(f_{p[1]}(p[2])-\mean{p[1]}{p[2]}{\omega_0}\bigr)\\
  &+p[1](p[2]+\omega)^2
      \bigl(f_{p[2]}(\omega)-\mean{p[2]}{p[3]}{\omega}\bigr).
\end{align*}
Each term compares the value of the kernel at one end of an
interval with its mean over the interval.

\emph{Exclude an interior minimum.} Suppose \(p[2]\le p[0]\) and \(p[2]\le p[3]\). The last
term is positive, because the interval from \(p[3]\) to \(\omega\) lies in
\([p[2],\infty)\), where \(f_{p[2]}\) increases. For the first two terms
write \(p\coloneqq p[1]\), \(p'\coloneqq p[2]\) and \(q\coloneqq q_1\).
By \eqref{eq:arc-update}, \(p+\omega=q(p+p[0])\) and \(p+\omega_0=q\tau\).
So by \eqref{eq:mixed-floor} the two means are \(\arcmean(p/(p+\omega),q)\) and
\(\arcmean(p/\tau,1/q)\), and the two values are the same expressions with \(1\)
in the second argument. We need two elementary bounds for their difference.
For \(q>1\), the two logarithm differences
\(\eta_{\log}(q)\coloneqq q-1-\log q\) and
\(\zeta_{\log}(q)\coloneqq q\log q-q+1\) are positive and satisfy
\begin{equation}\label{eq:reverse-pade}
 (2q+1)\eta_{\log}(q)<(q+2)\zeta_{\log}(q),\qquad \eta_{\log}(q)<\zeta_{\log}(q).
\end{equation}
The differences \(\eta_{\log},\zeta_{\log}\) vanish at \(1\) and are
increasing for \(q>1\). Subtract \(3(q^2-1)/(q^2+4q+1)\) from \(\log q\).
The difference vanishes at \(1\) and has derivative
\[
 \frac{(q-1)^4}{q(q^2+4q+1)^2}>0.
\]
Clearing the positive denominator gives the first inequality in
\eqref{eq:reverse-pade}. The second follows from \((2q+1)/(q+2)>1\).

The first two terms of $\Omega$ therefore have the sum
\[
 \frac{p}{q(q-1)}\Bigl(\omega\,\zeta_{\log}(q)\,(qp'+p)
      -qp'\,\eta_{\log}(q)\,(qp+\omega)\Bigr).
\]
The expression in parentheses increases with \(\omega\), since
\(\eta_{\log}<\zeta_{\log}\), and \(p[0]\ge p'\) means
\(\omega\ge qp'+(q-1)p\). At this value of \(\omega\) replace
\(\zeta_{\log}(q)\) by its strict lower bound in \eqref{eq:reverse-pade}.
The resulting lower bound for \(q+2\) times the expression is
\((q-1)\,\eta_{\log}(q)\bigl((qp'-p)^2+2qp^2\bigr)>0\).
So \(\Omega>0\), a contradiction.
\end{proof}

\subsection{Returning to the preceding control}

\begin{lemma}[Three-arc inequalities]\label{lem:reverse-turn}
If the control labels on visits \(k,k+1,k+2\) of a normal walk are
\(i,j,i\) with \(i\ne j\), their active margins satisfy
\[
 p[k]\, p[k+2]<p[k+1]^2.
\]
If their switch signs are \(-,+\), then \(p[k]<p[k+2]\);
if their signs are \(+,-\), then \(p[k+2]<p[k]\).
\end{lemma}
\begin{proof}
Visit \(k+1\) is a turn. By \eqref{eq:arc-factors} its factor is
\(\tau_{k+1}/\tau_k\) or \(\tau_k/\tau_{k+1}\) according to the
signs, and it exceeds one. This orders the outer margins as stated. Put
\(x\coloneqq p[k+1]\), and let \(s_<\) and \(s_>\) be the smaller and the larger
outer margin. By Lemma~\ref{lem:secant}(b), \(8\sigma_k=8\sigma_{k+1}\)
is the mean of \(f_x(y)=1-xy/(x+y)^2\) over
\([s_<,s_>]\). The switch at the smaller outer margin is the reverse one,
so by Lemma~\ref{lem:secant}(a)
\[
 f_x(s_>)\le 8\sigma_k\le f_x(s_<).
\]
The endpoint difference factors as
\[
 f_x(s_<)-f_x(s_>)=
 \frac{x(s_>-s_<)(x^2-s_<s_>)}{(x+s_<)^2(x+s_>)^2}.
\]
The switch inequalities make this nonnegative. If $s_<s_>=x^2$,
the distinct endpoints straddle $x$ and have the same value of $f_x$.
Throughout the open interval $f_x$ is strictly smaller than that common
value, so its mean violates the lower switch inequality. Thus $s_{<}\,s_{>}<x^2$.
\end{proof}

\subsection{The permitted reverse runs}

\begin{lemma}[A reverse run and its center]\label{lem:reverse-run}
Every reverse switch of a normal period belongs to a run of exactly
two. The active margin at the center of such a run is strictly below
the active margins of the two visits before it and the two after it.
\end{lemma}
\begin{proof}
If every switch were reverse, choose a least-margin visit \(k_*\).
The four visits from \(k_*-2\) to \(k_*+1\) contradict
Lemma~\ref{lem:reverse-four}. The argument uses the extended visits,
including any that cross the period cut.

Now consider a maximal reverse run of length \(n_{\rm rev}\) bounded
by forward switches. Its reverse switches are those out of visits
\(k,\ldots,k+n_{\rm rev}-1\). The switches out of \(k-1\) and
\(k+n_{\rm rev}\) are forward. At the entry,
Lemma~\ref{lem:reverse-turn} gives
\[
 p[k+1]<p[k-1],\qquad p[k+1]<p[k].
\]
For the second inequality, if \(p[k]\leq p[k+1]\), then \(p[k]\)
would be at most both of its outer neighbors, contradicting the
strict product inequality.  The same argument at the exit gives
\[
 p[k+n_{\rm rev}-1]<p[k+n_{\rm rev}+1],\qquad
 p[k+n_{\rm rev}-1]<p[k+n_{\rm rev}].
\]
When \(n_{\rm rev}=1\), the two conclusions contradict each other.
When \(n_{\rm rev}\geq3\), choose a smallest margin among the visits
\(k,\ldots,k+n_{\rm rev}\). It lies at neither endpoint. If it is at
\(k+1\), use the four-arc window starting at \(k\); otherwise, if
it is at \(k_*\geq k+2\), use the window starting at \(k_*-2\).
In either case Lemma~\ref{lem:reverse-four} is contradicted.
We have proved
\begin{equation}\label{eq:reverse-run}
 n_{\rm rev}=2,\qquad
 p[k+1]<\min\{p[k-1],p[k],p[k+2],p[k+3]\}.
\end{equation}
\end{proof}
This proves Proposition~\ref{prop:reverse}.

\subsection{The switch floor}

\begin{lemma}[Lower bound at every switch]\label{lem:switch-floor}
At every switch of a normal period the switch form value satisfies
\begin{equation}\label{eq:reverse-norm-floor}
 \sigma_k\geq3/32.
\end{equation}
\end{lemma}
\begin{proof}
At a forward switch the claim is \(\sigma_k\geq \sigma^*_k\geq3/32\), by
Lemma~\ref{lem:secant}(a). Every reverse switch touches a turn
by Lemma~\ref{lem:reverse-run}. At a turn the common incident
form value is at least \(3/32\) by Lemma~\ref{lem:secant}(b).
\end{proof}

\subsection{Positivity of the switch form}

\begin{lemma}[Positivity of the switch form]\label{lem:mixed-elliptic}
The switch form \(S\) of every normal vertex period is positive
definite. In particular \(d>0\).
\end{lemma}
\begin{proof}
Since \(\sigma_0\ge3/32>0\), it suffices to exclude \(\det S\le0\). Assume it.

\emph{Signs of the cross pairings.} At a same-sign visit, \eqref{eq:gram}
and \eqref{eq:reverse-norm-floor} give
\(\sigma_{k-1,k}^2\ge \sigma_{k-1}\sigma_k\ge(3/32)^2\). At a visit with two forward
switches, \(p[k-1]p[k]<4\) gives \(\gamma_k<\rho_k^-\), so
\(16\sigma_{k-1,k}\ge 16\sigma^*_{k-1,k}>-1\) by Lemma~\ref{lem:stationary}. At a reverse
center both shares are below \(1/2\) by \eqref{eq:reverse-run}, so
\(16\sigma_{k-1,k}\le 16\sigma^*_{k-1,k}<1\). As \(3/32>1/16\),
\begin{equation}\label{eq:reverse-pairing-signs}
 \sigma_{k-1,k}>0\quad\hbox{at a visit with two forward switches},\qquad
 \sigma_{k-1,k}<0\quad\hbox{at a reverse center}.
\end{equation}

At every visit that is not a turn, \eqref{eq:reverse-pairing-signs}
is precisely the sign condition of Lemma~\ref{lem:one-way}. It gives
$\det S>0$, a contradiction.
\end{proof}

\subsection{The two shares at a reverse center}

\begin{lemma}[Data at a reverse center]\label{lem:centre-data}
At a reverse center both margin shares are below \(1/2\). Their product
bounds the center scale from above. Each incident form value lies
between the universal floor and its reverse-switch bound.
\end{lemma}
\begin{proof}

At a reverse center \(k\),
\begin{equation}\label{eq:reverse-centre-domain}
 \begin{gathered}
 0<\rho_k^\pm<\tfrac12,\qquad 0<\gamma_k<\rho_k^-\rho_k^+,\\
 \tfrac34\leq 8\sigma_{k-1}\leq1-\rho_k^-+(\rho_k^-)^2,\qquad
 \tfrac34\leq 8\sigma_k\leq1-\rho_k^++(\rho_k^+)^2 ,
 \end{gathered}
\end{equation}
and the cross pairing and determinant satisfy
\begin{equation}\label{eq:reverse-centre-gram}
\begin{aligned}
 16\sigma_{k-1,k}
 &=1+\rho_k^-+\rho_k^+-\gamma_k+\log\frac{\gamma_k}{\rho_k^-\rho_k^+}
       -\frac{1-8\sigma_{k-1}}{\rho_k^-}-\frac{1-8\sigma_k}{\rho_k^+},\\
 (1-\gamma_k)^2\det S&=16(\sigma_{k-1}\sigma_k-\sigma_{k-1,k}^2).
\end{aligned}
\end{equation}

The strict minimum \eqref{eq:reverse-run} gives \(\rho_k^\pm<1/2\), and
\(\gamma_k/(\rho_k^-\rho_k^+)=q_k^{-1}<1\). The bounds on the form values
are Lemma~\ref{lem:switch-floor} and Lemma~\ref{lem:secant}(a). The
identities are \eqref{eq:stationary} and \eqref{eq:gram} with
\(\mu_k=4/(1-\gamma_k)\).
\end{proof}

\section{Area and winding bounds for the frame costate}\label{app:budget}

Area controls the speed of the polar angle, hence the determinant of
the switch form. Winding gives a second constraint: measured in the
metric of that form, the edge directions make one turn around the
boundary. The resulting angle sum will bound the length of a forward
period in Section~\ref{app:forward-long}. A comparison across two forward visits also locates the least active margin relative to the circular state. In a mixed period it identifies where to mark the walk.

\begin{lemma}[Elliptic sheet and determinant bound]\label{lem:elliptic-sheet}
In a normal vertex period the frame costate is on the elliptic
sheet through \(-J\). If the period is competitive, then
\begin{equation}\label{eq:spectral-cap}
 \det S\le\frac1{12}\left(\frac{3\Ao}{\pi}-\frac32\right)^2
                 <\frac{9193}{50000}.
\end{equation}
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:mixed-elliptic} the momentum form
\(\det(\Lambda\mathbf u,\mathbf u)\) of the proof of
Lemma~\ref{lem:switch-form} is positive definite, where
\(\Lambda=\Lambda_1(0)\). A traceless matrix of determinant \(d_1^2>0\) is
conjugate in \(\SL\) to \(d_1J\) or to \(-d_1J\), and
\(\det(-J\mathbf u,\mathbf u)=|\mathbf u|^2\). Consequently
\(\Lambda_1(0)=-d_1hJh^{-1}\) for some \(h\in\SL\). Apply the
area estimate of Lemma~\ref{lem:casimir-budget} with \(A\le\Ao\).
The rational upper bound follows from \(\Ao<3.12606\) and
\(\pi>3.14159\), with exact comparisons in
Claim~\ref{ver:budget}.
\end{proof}

\subsection{Winding in the switch metric}

The positive definite switch form $S$ defines a Euclidean metric on
the plane of the disk, called the \emph{switch metric}. Its determinant
is $d$ in standard coordinates and $d/12$ in the basis of
Lemma~\ref{lem:switch-form}. A point of the edge of switch $k$ and its
edge vector span a parallelogram of standard area \(1/4\), so
\(16\sigma_k\) times the squared distance of the edge from the center is
\(d\), in the switch metric. For the octagon this is the metric of
Figure~\ref{fig:edges}. At a visit with two switches of the same sign, let
\(\varphi_k\in(0,\pi)\) be the angle between \(\mathbf y_{k-1}\) and
\(\mathbf y_k\) in the switch metric,
\begin{equation}\label{eq:switch-angle}
 \cos\varphi_k=\frac{\sigma_{k-1,k}}{\sqrt{\sigma_{k-1}\sigma_k}}.
\end{equation}

\begin{lemma}[Winding in the switch metric]\label{lem:switch-winding}
The angles of a normal vertex period of area below \(\pi\) satisfy
\begin{equation}\label{eq:angle-sum}
 \sum_{\text{reverse centers}}(\varphi_k-\pi/3)
     +\sum_{\text{two forward switches}}(\pi/3-\varphi_k)=\pi/3.
\end{equation}
In particular, under this area bound an all-forward walk has
$\sum_k\varphi_k=(N-1)\pi/3$.
\end{lemma}
\begin{proof}
First observe that $N>1$. Indeed a single visit cannot be a turn, and
$\mathbf y_{k+1}=\pm\mathbf y_k$ would contradict the nonzero
determinant at that visit in Lemma~\ref{lem:switch-form}. Thus every
visit has duration strictly less than $t_f$.
By Lemma~\ref{lem:reconstructed-area} the contact curve
\(\mathbf c(t)\coloneqq g(t)\mathbf s_0^*\) runs once around the boundary of
a convex disk in the time \(6t_f\), and
\(\mathbf c(t+3t_f)=-\mathbf c(t)\). Hence the direction of its velocity
has a continuous nondecreasing argument \(\varphi(t)\) in the switch metric,
and \(\varphi(t+3t_f)=\varphi(t)+\pi\). The other contacts are time shifts,
\(g(t)\mathbf s_r^*=\mathbf c(t+rt_f)\). With the contact labels \(r_k\) of the
proof of Lemma~\ref{lem:switch-form}, the vector with coordinates
\(\mathbf y_k\) is therefore a positive multiple of
\(\epsilon_k\dot{\mathbf c}(t'_k)\), where \(t'_k\coloneqq t_{k+1}+r_kt_f\).

At a turn \(r_k=r_{k-1}\), and the velocity keeps its direction from
\(t'_{k-1}\) to \(t'_k\). At a visit that is not a turn,
\(t'_k-t'_{k-1}=\Delta t_k-\epsilon_kt_f\). This lies between \(-t_f\) and
\(0\) at a visit with two forward switches, and between \(t_f\) and
\(2t_f\) at a reverse center. In both cases \(\varphi\) changes by at most
\(\pi\), so the change is the angle between the two velocities with its
sign: \(\varphi(t'_k)-\varphi(t'_{k-1})=-\epsilon_k\varphi_k\). Over a period
\(t'_N-t'_0=(1-\signedcount)t_f\), because \(r_N=r_0-\signedcount\), and \(1-\signedcount\) is a multiple of
\(3\). Hence the sum of \(\varphi_k\) over the reverse centers minus the
sum over the visits with two forward switches is \((1-\signedcount)\pi/3\). By the
proof of Lemma~\ref{lem:switch-form}, \(\signedcount\) equals the number of visits with
two forward switches minus the number of reverse centers. This gives
\eqref{eq:angle-sum}.
\end{proof}

\subsection{The form at a common forward switch}

\begin{lemma}[Forward switch comparison]\label{lem:forward-stationarity}
At consecutive visits $k-1,k$ with forward switches at both ends,
the outgoing value at visit $k$ satisfies
\[
 \frac18\arcmean(\rho_k^+,q_k)\ \le\ \sigma_k\ \le\ \sigma_k^{\max},
\]
where $\sigma_k^{\max}$ is the upper bound transported from the
preceding visit in \eqref{eq:forward-balance}.
\end{lemma}
\begin{proof}
For this comparison measure all margins
in units of \(p[k]\). At the common switch the margins are \(z,1,m\),
where \(z=p[k-1]/p[k]\) and \(m\) is the unused margin. Write
\(w=p[k+1]/p[k]\) and \(h=q_{k-1},\ q=q_k\).
The margin quadric and the arc factors give
\[
 (1+z)(1+m)=1+4/p[k]^2,\qquad q=(1+w)/(1+m).
\]
At the preceding switch the unused margin in the same units is
\(p=(1+z)/h-z\). The margin of each label along the two visits is
\[
\begin{array}{c|ccc}
 \text{label}&\text{entry to }k-1&\text{common switch}&\text{exit from }k\\
 \hline
 i_{k-1}&z&z&(1+z)/q-1\\
 i_k&p&1&1\\
 i_{k+1}&(z+m)h-z&m&w
\end{array}
\]
The unchanged entries are the active margins. The means in
\eqref{eq:secant} are invariant under the common change of scale.

At visit \(k-1\) the outgoing arc bound gives \(8\sigma_{k-1}\ge\mean{z}{p}{1}\);
at visit \(k\) it gives \(8\sigma_k\ge\mean{1}{m}{w}\).

For the preceding arc use brackets for the ordinary mean in $r$ on
$[1,h]$. With $s=1+z$, the two stationarity equations give
\begin{equation}\label{eq:forward-balance}
 \begin{gathered}
 \lambda\bigl(8\sigma_k-\mean{1}{m}{w}\bigr)
                  +8\kappa(\sigma_k-\sigma_k^{\max})=0,\\
 8\sigma_k^{\max}=f_1(m)+
 \frac{\langle(1-r^{-1})(z/r-m)\rangle_{1,h}
       -(ms^2/z)(8\sigma_{k-1}-f_1(z))}{(1+m)^2},\\
 \lambda=(q-1)[1+s(h-1)],\quad\kappa=z(h-1).
 \end{gathered}
\end{equation}
At the common switch the edge relation reads
\[
 (z+m)\mathbf y_{k-2}=s\mathbf y_{k-1}-(1+m)\mathbf y_k.
\]
Use this vector in stationarity at \(k-1\), and use stationarity at \(k\)
to eliminate $\sigma_{k-1,k}$. The two logarithmic terms are accounted
for by the following evaluations:
\[
\begin{aligned}
 \mean{1}{m}{w}&=1+\frac1{(1+m)(1+w)}-\frac{\log q}{(1+m)(q-1)},\\
 \langle(1-r^{-1})(z/r-m)\rangle_{1,h}
 &=(z+m)\left(\frac{\log h}{h-1}-1\right)+z(1-1/h).
\end{aligned}
\]
Substitution in \eqref{eq:mixed-centre-pairing} gives
\eqref{eq:forward-balance}, as verified in Claim~\ref{ver:forward-window}.
The first difference in \eqref{eq:forward-balance} is nonnegative by the arc bound. Since both weights are positive, $\sigma_k\le\sigma_k^{\max}$.
\end{proof}

\subsection{The margin at a forward minimum}

\begin{lemma}[Forward minimum]\label{lem:forward-floor}
If a normal period has four consecutive forward switches and the middle
visit has the least margin among the five visits, its margin is greater
than \(2/\sqrt3\). In particular every active margin of a normal all-forward
period is greater than \(2/\sqrt3\).
\end{lemma}
\begin{proof}
Number the five visits $k-2,\ldots,k+2$, with $k$ the middle visit. Use the coordinates of \eqref{eq:forward-balance} there.
Reflection and time reversal allow \(1\le z\le w\). Suppose
\(p[k]\le2/\sqrt3\), so \((1+z)(1+m)\ge4\). We distinguish which side
of the active margin contains the unused margin \(m\).

If \(m\ge1\), the next active margin \(w\) exceeds \(m\), since
\(q>1\). Hence \(8\sigma_k\ge f_1(w)>f_1(m)\) by the switch bound.
We show that the preceding arc forces the opposite inequality. Write
\(l=1-1/h\) and
\[
 b_{\log}(h)=\frac{1+h^{-1}}2-\frac{\log h}{h-1}
     =\sum_{n\ge2}\frac{l^n}{n(n+1)} .
\]
Thus the preceding-arc mean equals \((z-m)l/2-(z+m)b_{\log}(h)\).
Insert \(8\sigma_{k-1}\ge\mean{z}{p}{1}=\arcmean(z/s,h)\) in \eqref{eq:forward-balance}
and collect this same logarithmic remainder. The result is
\[
 (1+m)^2(8\sigma_k^{\max}-f_1(m))
 \le \frac l2\{z(1-m)-m(z-1)(h-1)\}
           -(z+m+msh)b_{\log}(h)<0 .
\]
This contradicts \(\sigma_k\le\sigma_k^{\max}\).

Now \(m<1\). The active margin at visit \(k-2\), in the same units,
is \((z+m)h-z\ge1\), so \(0<p\le m\). At the outgoing switch of
visit \(k\) the unused margin is
\((4/p[k]^2-w)/(1+w)\le m\), since \(w\ge z\). Applying the same
observation on the other side, the unused margin at the far switch
of visit \(k+1\) is also at most \(m\). For \(y\le1\le z\le w\),
\(f_z(y)\) decreases in \(y\) and increases in \(z\). The two
neighboring arc bounds and convexity of \(f_z\) on \([0,1]\) give
\[
 8\sigma_{k-1}\ge\mean{z}{p}{1}\ge u_0\coloneqq f_z((1+p)/2),\qquad
 8\sigma_k\ge\mean{z}{m}{1}\ge v_0\coloneqq f_z((1+m)/2).
\]

We may shorten the following interval \([m,w]\) to \([m,z]\) in
the necessary comparison. Indeed
\[
 (q-1)\bigl(8\sigma_k-\mean{1}{m}{w}\bigr)
       =\frac1{1+m}\int_m^w (8\sigma_k-f_1(y))\,dy .
\]
The removed integral is nonnegative because \(8\sigma_k\ge f_1(w)\) and
\(f_1\) increases on \([z,w]\). On the remaining interval use
\(8\sigma_k\ge v_0\). In the second term of \eqref{eq:forward-balance}, use
\(8\sigma_{k-1}\ge u_0\), which decreases \(\sigma_k^{\max}\) as \(8\sigma_{k-1}\) increases. Thus the
left side, evaluated at \(w=z,\ 8\sigma_{k-1}=u_0,\ 8\sigma_k=v_0\), must be nonpositive.

Only a rational sign remains. With \(b=(z-m)/(2+z+m)\), the series
for \(\log((1+b)/(1-b))\) gives
\[
 \mean{1}{m}{z}\le
 1+\frac1{(1+m)(1+z)}
       -\frac{2}{2+z+m}(1+b^2/3).
\]
The preceding-arc mean is at most \((z-m)l/2-(z+m)l^2/6\). Replacing both by these upper
bounds gives a lower bound on the shortened left side. It is strictly
positive by Claim~\ref{ver:forward-window}. The exact check uses the
nonnegative coordinates
\[
 \frac{m-p}{1-m},\qquad \frac{p}{1-m},\qquad (1+z)(1+m)-4 .
\]
After substitution the numerator and denominator have positive
constant terms and all their nonzero coefficients are positive.
This contradicts stationarity and proves the lemma.
\end{proof}

\begin{corollary}[The least active margin]\label{cor:least-margin}
The least active margin of a normal all-forward period exceeds $2/\sqrt3$,
the margin at the circular state. In a normal mixed period it is smaller
than $2/\sqrt3$, and every visit attaining it is a reverse center.
\end{corollary}
\begin{proof}
The forward assertion is Lemma~\ref{lem:forward-floor}. In a mixed walk there is a reverse center by Proposition~\ref{prop:reverse}.
A reverse center of margin \(p\) has larger neighbors by
\eqref{eq:reverse-run}. Positive duration gives \(4p^2<4+p^2\), hence
\(p<2/\sqrt3\). A turn has a smaller reverse center next to it. If
the minimum had two forward switches, a reverse switch just beyond
either one would again give a smaller center. Otherwise the surrounding
four switches would be forward and Lemma~\ref{lem:forward-floor}
would place the minimum above \(2/\sqrt3\). Thus every least-margin visit is a reverse center.
\end{proof}

\section{Excluding mixed periods}\label{app:mixed}

\emph{Proposition~\ref{prop:mixed}. A competitive normal walk whose active
margins are all at least $2/15$ has only forward steps.}

Assume for contradiction that a period satisfying the hypotheses contains a reverse switch.
An entirely reverse period has already been excluded in
Lemma~\ref{lem:reverse-run}. In a mixed period mark a visit of least
active margin and number it $0$. It is a reverse center by
Corollary~\ref{cor:least-margin}. Reflection and time reversal allow us
to take $p[1]\le p[-1]$. The incoming turn then gives a quantitative
bound on the form at the marked center. On the other side that bound
forces exactly two turns before the next reverse center. These first two
steps apply to every normal mixed period. The final comparison uses the
area bound and the lower bound $p[0]\ge2/15$.

\subsection{The turn preceding the minimum}

\begin{proposition}[Order of the intervening turns]\label{prop:turn-order}
Suppose two consecutive reverse centers are separated by exactly two
turns. If the margin at the first center is at most that at the second, the
same ordering holds for the two turn margins. Equal center margins give
equal turn margins.
\end{proposition}
\begin{proof}
Write the successive margins as $a,e,x,y$, with $a\le y$. Both centers
are smaller than either turn by \eqref{eq:reverse-run}.
Since the two turn visits share a switch, their means are equal:
$\mean{e}{a}{x}=\mean{x}{y}{e}$. Suppose $e>x$. For $0<\lambda<1$
put $p=(1-\lambda)a+\lambda x$ and $z=(1-\lambda)y+\lambda e$.
Then $e/p>z/x$ since $p<x$ and $z<e$. Also $ez>xp$, by linear
interpolation between $ey>xa$ and $e^2>x^2$. Thus
$e/p>\max(z/x,x/z)$. The value $f_e(p)$ increases strictly with
$|\log(e/p)|$ and therefore exceeds $f_x(z)$ at every interior point
of these parametrizations. Integrating contradicts equality of the means.
If $a=y$, read the same argument in the other direction.
\end{proof}
\begin{lemma}[Loss at the preceding turn]\label{lem:mixed-loss}
At the incoming switch of the marked reverse center, the
deficit per unit incoming share
\[
                  \frac{\sigma^*_{-1}-\sigma_{-1}}{\rho_0^-}
\]
has a positive lower bound depending only on the outgoing shares
\(\rho_0^+\) and \(\rho_1^+\).
\end{lemma}
\begin{proof}
Write the five successive active margins as
\[
 x\xrightarrow{+}e\xrightarrow{-}\underbrace{a}_{\text{marked}}
       \xrightarrow{-}b\xrightarrow{+}c,\qquad x,c>a,\quad e\ge b>a .
\]
Write \(\xi=1-2\rho_0^+=(b-a)/(b+a)\) and
\(\xi u=1-2\rho_1^+=(c-b)/(c+b)\). The normalization by \(\xi>0\)
measures both changes in units of the marked turn. By the turn equation,
$8\sigma_0=\mean{b}{a}{c}$. In the integral defining this mean, set
$y=(b-p)/(b+p)$. Since $4f_b(p)-3=y^2$, $32\sigma_0-3$ is the mean
of $y^2$ on $[-\xi u,\xi]$
with density proportional to \((1+y)^{-2}\). The forward switch gives
$32\sigma_0-3\ge\xi^2u^2$, the value of $y^2$ at the left endpoint.
Thus $y^2$ minus its weighted mean changes sign only from negative
to positive as $y$ increases. Removing the decreasing weight raises
the mean. Integrating with constant weight gives
\begin{equation}\label{eq:mixed-moment}
 u^2\le m=\frac{32\sigma_0-3}{\xi^2}\le\frac{1-u+u^2}{3},
 \qquad -1<u\le\tfrac12 .
\end{equation}
The lower endpoint follows from \(c>a\) and the upper one from the two
bounds on \(m\).

Put \(r=x/a-1\) and \(r_*=(7/8)\xi\min(1,1+u)\). We claim \(r>r_*\).
If $x$ is a turn, the next reverse center beyond it has margin at least
$a$. Proposition~\ref{prop:turn-order}, read from the marked center
toward that center, gives $x\ge e\ge b$. Since $b/a-1=2\xi/(1-\xi)$,
this proves the claimed strict inequality in this case.

If \(x\) has two forward switches, transport across \(e\) yields
\(\nu\mathbf y_{-3}=-\mathbf y_0-\omega\mathbf y_{-1}\), where
\(\nu=1+\gamma_0r(2+r)\) and \(\omega=\gamma_0r(2/\rho_0^-+r)\).
The margin \(y\) before \(x\) satisfies \((y+x)(x+e)>4+x^2\) by
positive duration. The forward-switch floor applied to the squared
norm of the transported vector gives
\begin{equation}\label{eq:mixed-far-floor}
 8(\sigma_0+2\omega\sigma_{-1,0}+\omega^2\sigma_{-1})
 \ge \tfrac34\nu^2+
 \bigl[\nu/2-\gamma_0(1+r)(1/\rho_0^-+r)\bigr]_+^2 ,
 \qquad [z]_+=\max(z,0).
\end{equation}
The center equation \eqref{eq:reverse-centre-gram} bounds the cross
pairing using the two diagonal values. Claim~\ref{ver:mixed-loss}
shows that their ceilings already contradict \eqref{eq:mixed-far-floor}
for \(r\le r_*\). This proves the claim about \(x\).

Now \(8\sigma_{-1}=\mean{e}{a}{x}\ge f_e(x)\). The kernel decreases up to
\(e\) and then increases, so its mean on any initial subinterval of
\([a,x]\) is at least \(8\sigma_{-1}\). On \([a,a(1+r_*)]\) it is convex,
since \(a(1+r_*)<e\). Its endpoint average bounds its mean from above.
Subtracting from \(f_e(a)=8\sigma_{-1}^*\) and using \(\rho_0^-\le\rho_0^+\) gives
\begin{equation}\label{eq:short-loss}
 \frac{8(\sigma^*_{-1}-\sigma_{-1})}{\rho_0^-}\ge\eta,\qquad
 \eta=\frac{(1-\rho_0^+)r_*(\xi-r_*(\rho_0^+)^2)}
                  {2(1+r_*\rho_0^+)^2}>0 .
\end{equation}
\end{proof}

\subsection{The forced short connection}

\begin{proposition}[The forced short connection]\label{prop:mixed-short-forced}
In a finite normal mixed period, mark a visit of least active margin. On the
side of its smaller neighboring turn, exactly two turns separate the
marked center from the next reverse center. In case of equality either
side may be chosen.
\end{proposition}
\begin{proof}
The switch entering visit \(2\) is forward. We claim that visit \(2\) is a turn. Suppose its outgoing switch
is also forward. Throughout this proof measure margins and their sums
$p[j],\tau_j$ in units of the original $\tau_0=p[0]+p[1]$, and
$\mu_j$ in units of its square. Form pairings, shares, scales and arc
factors keep their original values. In these units $\tau_0=1$,
$p[0]=\rho_0^+$, $\mu_0>1$, and $q_2=\tau_1\tau_2/\mu_2$.
The turn at visit 1 reverses its switch vector. With
\(\omega=\tau_1^2-1\), edge transport gives
\[
 \mu_2\mathbf y_2
       =-\mu_0\mathbf y_{-1}-\omega\mathbf y_0,\qquad
 \mathbf y_1=-\mathbf y_0 .
\]
These two identities determine \(\sigma_{1,2}\) and \(\sigma_2\) from
the pairings at the marked center.

To use the loss \eqref{eq:short-loss}, let \(x\) vary through values
of the incoming share and \(y\) through values of the incoming form
\(\sigma_{-1}\). Keep the right-hand margins, \(\gamma_0\), and
\(\sigma_0\) fixed. The center equation \eqref{eq:reverse-centre-gram}
determines \(\sigma_{-1,0}\) for each pair \((x,y)\).
First raise \(y\) to its ceiling \(8y=1-(1+\eta)x+x^2\), then
follow the ceiling down to \(x_0=\gamma_0/\rho_0^+<\rho_0^-\).
The marked arc has zero duration at this comparison point. We denote
the resulting form entries by an overbar. For subsequent use,
\begin{equation}\label{eq:mixed-comparison}
 \begin{aligned}
 8\bar\sigma_{-1}&=1-(1+\eta)x_0+x_0^2,\\
 16\bar\sigma_{-1,0}
   &=\rho_0^+-(1-8\sigma_0)/\rho_0^++(2-\rho_0^+)x_0-\eta .
 \end{aligned}
\end{equation}
The logarithm in the center equation has vanished, while the loss
\(\eta\) remains.

At visit 2 the stationarity residual \(r_2(x,y)\) vanishes at the
actual data. In the chosen units \eqref{eq:stationary} gives
\begin{equation}\label{eq:mixed-forward-residual}
 \begin{aligned}
 r_2={}&\tau_1(1-8\sigma_0)+\tau_2(1-8\sigma_2)\\
 &+p[2]\bigl(16\sigma_{1,2}-1-p[2]/\tau_1
 -p[2]/\tau_2+p[2]^2/\mu_2-\log q_2\bigr).
 \end{aligned}
\end{equation}
Both parts of the comparison lower this residual, the second strictly.
Indeed, with \(y(x)=[1-(1+\eta)x+x^2]/8\) along the ceiling,
\[
 \frac{\partial_y r_2}{8}=
 \frac{\mu_0[p[2]\mu_2-
          \tau_2(\omega+\mu_0x)]}{x\mu_2^2}<0,\qquad
 \frac{d}{dx}r_2(x,y(x))=
 (2x-1)\frac{\partial_y r_2}{8}+\eta\tau_2
                       (\mu_0/\mu_2)^2>0 .
\]
For the first sign use \(\tau_2\ge\mu_2/\tau_1\),
\(\mu_0x\ge\rho_0^+\), and
\(\omega+\rho_0^+-p[2]\tau_1
=(1-\rho_0^+)(p[2]-\rho_0^+)>0\).
Stationarity would therefore give \(\bar r_2<0\).

The arc at visit 2 also bounds its own duration. Set \(h=1-1/q_2\)
and use \(\xi,u,m\) from \eqref{eq:mixed-moment}. Since
\(2\rho_2^--1=\xi u\), the incoming secant bound gives
\[
 \xi^2m\ge 4\arcmean(\rho_2^-,q_2)-3
 =\frac1h\int_0^h\left(\frac{\xi u+z}{1-z}\right)^2\,dz .
\]
The integrand dominates \((\xi u+z)^2\), and for \(u\ge0\) it also
dominates \([\xi u+(1+\xi u)z]^2\). Integrating and using the upper
moment bound gives the first inequality below. The second is the
positive unused margin condition at the outgoing switch (in original units, $p[2]p[3]<4$):
\begin{equation}\label{eq:mixed-duration}
 h(1+\max(0,\xi u))\le\xi(1-2u),\qquad h<(1-\xi u)/2 .
\end{equation}
On this range Claim~\ref{ver:mixed-forward} gives \(\bar r_2\ge0\).
The calculation is affine in \(\mu_0\) after denominators are
cleared, and affine in the turn moment \(m\). This contradicts the
strict sign. Thus visit 2 turns, and its reverse switch starts a pair
by Proposition~\ref{prop:reverse}.
\end{proof}

\subsection{Stationarity at the second reverse center}

We now use competitiveness to bound the scale at every reverse center.
The lower margin bound enters only at the end of the proof of
Proposition~\ref{prop:mixed}.

\begin{lemma}[Scale of a reverse center]\label{lem:centre-scale}
Every reverse center of a competitive mixed normal period has
\(\gamma_k<3/20\), or equivalently \(p[k]^2<12/17\).
\end{lemma}
\begin{proof}
Suppose $\gamma_k\ge3/20$. We seek a lower bound for $\det S$ on
this range. First minimize the Gram expression in the incident form
values at fixed shares and scale. Then minimize the remaining bound
over $3/20\le\gamma\le1/4$.
Let \(\gamma=\gamma_k\) and \(c=16\sigma_{k-1,k}\). The Gram identity
gives \(16(1-\gamma)^2\det S=256\sigma_{k-1}\sigma_k-c^2\).
For either share \(r=\rho_k^-,\rho_k^+\) the diagonal ceilings imply
\(c<-1+2(\rho_k^-+\rho_k^+)-\rho_k^-\rho_k^+<3r/2\).
By the center equation the derivative of \(c\) in the corresponding
diagonal entry is \(8/r\). The other diagonal entry is at least
\(3/32\), so decreasing either entry lowers the Gram expression.
Lower both to \(3/32\).

Suppose \(3/20\le\gamma<1/4\), and let \(c_0\) be \(c\) at these lower
values. Each share contributes \(r-1/(4r)-\log r\), an increasing
function. Its upper limit at \(r=1/2\) gives
\(c_0\le1-\gamma+\log(4\gamma)\). For a lower bound put \(r_1=\rho_k^-\) and reduce the other share
to \(\gamma/r_1\); then \(r_1+\gamma/r_1\le1/2+2\gamma\) and its
coefficient is \(1-1/(4\gamma)<0\). Thus \(c_0\ge1+\gamma-1/(8\gamma)>0\).
Using \(\log z\le2(z-1)/(z+1)\) for \(0<z\le1\) now gives
\[
 \det S\ge b_{\rm ctr}(\gamma)\coloneqq
 \frac{9/4-[1-\gamma+2(4\gamma-1)/(4\gamma+1)]^2}{16(1-\gamma)^2}.
\]
The last scalar minimization is explicit:
\[
 b_{\rm ctr}'(\gamma)=
 \frac{(1-4\gamma)^2(32\gamma^2-52\gamma+65)}
      {32(1-\gamma)^3(4\gamma+1)^3}\ge0,\qquad
 \min_{3/20\le\gamma\le1/4} b_{\rm ctr}(\gamma)=\frac{851}{4624}.
\]
The minimum occurs at $3/20$ and exceeds the determinant cap
$9193/50000$ in \eqref{eq:spectral-cap}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:mixed}]
By Proposition~\ref{prop:mixed-short-forced} the second center is visit 3.
Since $p[0]\le p[3]<\min(p[1],p[2])$,
Proposition~\ref{prop:turn-order} gives $p[1]\le p[2]$, hence $u\ge0$.
The intervening turns carry the same value \(8\sigma_0\).
On \([p[3],p[1]]\) the kernel $f_{p[2]}$ is convex
because \(p[1]\le p[2]\). Its mean on each half is at least its value
at the midpoint. Together with \eqref{eq:mixed-moment} this gives
\begin{equation}\label{eq:mixed-midpoints}
 \frac{f_{p[2]}((3p[3]+p[1])/4)+f_{p[2]}((p[3]+3p[1])/4)}2
 \le 8\sigma_0\le\tfrac34+\xi^2(1-u+u^2)/12 .
\end{equation}

For the transport from visit $0$ to visit $3$, measure every active margin
in units of the original $p[0]$. Thus $p[0]=1$ in the following calculation.
The ratios of the $\mu_j$, the shares, the scales and the pairings are
unchanged by this choice of units.
Put \(\nu=\mu_3/\mu_0=1+\gamma_0(p[3]^2-1)\) and
\(\omega=(1+p[3])^2-2(p[2]-1)(p[1]-p[3])\).
The two turns restore the direction of the switch vector. Thus
\(\mathbf y_2=\mathbf y_0\) and
\(\nu\mathbf y_3=\gamma_0\omega\mathbf y_0-\mathbf y_{-1}\).
In particular
\[
 \sigma_{2,3}=(\gamma_0\omega\sigma_0-\sigma_{-1,0})/\nu,\qquad
 \sigma_3=[\sigma_{-1}+(\gamma_0\omega)^2\sigma_0
                     -2\gamma_0\omega\sigma_{-1,0}]/\nu^2 .
\]
The incoming share is \(\rho_3^-=p[3]/(p[2]+p[3])\).
The outgoing share \(r=\rho_3^+\) lies between \(b_0=\gamma_3/\rho_3^-\)
and \(1/2\), where \(\gamma_3=\gamma_0 p[3]^2/\nu\).
The center equation requires the following residual to vanish at the actual data:
\begin{equation}\label{eq:mixed-second-row}
 r_3=1+\rho_3^--(1-8\sigma_0)/\rho_3^-+
 r-\gamma_3+\log(b_0/r)-(1-8\sigma_3)/r-16\sigma_{2,3}=0 .
\end{equation}
The ceiling \(8\sigma_3\le1-r+r^2\) and the decrease of \(2r-\log r\)
on this interval give
\(16\sigma_{2,3}\le\rho_3^--(1-8\sigma_0)/\rho_3^-+2b_0-\gamma_3\).

Keep \(r\) fixed and make the same comparison \((x,y)\) as in
\eqref{eq:mixed-comparison}. Here the residual increases:
\[
 \frac{\partial_y r_3}{8}=\frac{x+r\nu-\gamma_0\omega}{r\nu^2x}>0,\qquad
 \frac{d}{dx}r_3(x,y(x))=(2x-1)\frac{\partial_y r_3}{8}-\frac{\eta}{r\nu^2}<0 .
\]
For the first sign the numerator is at least
\(\gamma_0[1/\rho_0^++p[3]^2/\rho_3^--\omega]
=\gamma_0[p[1](p[2]-1)+p[2](p[1]-p[3])]>0\).
The cross pairing \(\sigma_{-1,0}\) increases by the marked-center
equation, so \(\sigma_{2,3}\) decreases. Both inequalities must
therefore hold at the comparison point:
\[
 \bar r_3\ge0,\qquad 16\bar\sigma_{2,3}\le
 \rho_3^--(1-8\sigma_0)/\rho_3^-+2b_0-\gamma_3 .
\]

Finally the physical lower bound $2/15$ on the marked margin gives
\(\gamma_0\ge1/226\); since \(\gamma_0<(\rho_0^+)^2\), this gives
\(\xi<7/8\). The scale bound at visit 3, its positive duration, and
the positive unused margin at the switch between visits $1$ and $2$ give
\begin{equation}\label{eq:short-scale-range}
 \frac1{226}\le\gamma_0\le\min\left\{(\rho_0^+)^2,\frac3{17p[3]^2+3},
 \frac{\rho_3^-}{\rho_3^-+(2-\rho_3^-)p[3]^2},\frac1{1+p[1]p[2]}\right\}.
\end{equation}
Claim~\ref{ver:short-local} excludes the two inequalities on this
scale interval, even allowing every form value between the two midpoint
bounds \eqref{eq:mixed-midpoints}. This proves Proposition~\ref{prop:mixed}.
\end{proof}

\begin{remark}[Mixed areas near the octagon]\label{rem:mixed-family}
Admissible mixed periods can have areas arbitrarily close to $\Ao$ from above.
Take six visits with signs \(-,+,-,-,+,-\), with two reverse centers of
margin \(a\) and four turns of margin \((1+\sqrt2)a\). Put
\(\xi\coloneqq1+\sqrt2\) and \(b\coloneqq a^2\). Each turn has factor
\(\sqrt2\) and each center has factor
\(q_{\rm rev}\coloneqq(b+4)/((1+\xi)^2b)\). These arcs have positive
duration for \(0<b<4/((1+\xi)^2-1)\). The two possible adjacent
margin products are \(\xi b\) and \(\xi^2b\), both below four.
Thus the switches have positive unused margins, and monotonicity on
each arc keeps the state in the triangle. The repeating margins and
the label offset give the state return.

In \eqref{eq:closure} the product of the three transfer matrices for a center and
its two turns has trace zero and determinant one, so its square is
\(-I\). The sum of the six switch signs is \(-2\), and
\(R^3=-I\). Thus \eqref{eq:closure} gives the frame return
by Lemma~\ref{lem:tangent} and the state return.
The signed area sum \eqref{eq:signed-action} gives
\[
 A(b)=\frac{\sqrt3}{2}\bigl(4+b(3-\xi^2\log 2-\log q_{\rm rev})\bigr).
\]
Its derivative is \(\tfrac{\sqrt3}{2}
(3-\xi^2\log 2-\log q_{\rm rev}+4/(b+4))<0\).
Indeed \(q_{\rm rev}>1\) and \(\xi^2\log2>4\), using
\(\xi^2>29/5\) and \(\log2>56/81\). At the limiting value \(q_{\rm rev}=1\)
the centers have zero duration. The four remaining arcs are forward,
with the octagon factor \(\sqrt2\). Thus the mixed areas converge to
\(\Ao\) from above, and there is no uniform positive area gap for all
admissible mixed periods. Claim~\ref{ver:examples} records the exact
identities for this example.
\end{remark}

\section{Forward periods}\label{app:forward-long}

The preceding sections give a lower bound on every active margin of an
all-forward period and an upper bound on the determinant of its switch
form. At a common switch the two stationarity equations turn these
bounds into a restriction on the sum of the incident angles. The total
turning then determines the number of visits.

\begin{proposition}[Length of a forward period]\label{prop:forward-long}
A competitive normal all-forward period has exactly four visits.
\end{proposition}
\begin{remark}[Regular walks]\label{rem:regular}
Consider the regular forward branch with $N=3m+1$, $m\ge1$,
on which all $q_k=q$ and $p[k]=p$. In the coordinates
\eqref{eq:tangent-triangular} every transfer matrix in \eqref{eq:closure} is
$h'_0(q)(R')^{-1}$, of trace $q$. The walk closes for
$q=2\cos\varphi$ with $\varphi=m\pi/N$, since then the product is
$(-1)^m I=R^{1-N}$. The arc-factor formula gives
$p^2=4q/(4-q)$. For a lift with the same symmetry, all diagonal
form values equal $\sigma_0$, and \eqref{eq:stationary} with
$\sigma_{k-1,k}=\sigma_0\cos\varphi$ and \eqref{eq:gram} give
\[
 8\sigma_0=\frac{2+q/4-\log q}{4-q},\qquad
 \det S=\mu_0^2\sigma_0^2\sin^2\varphi,\qquad
 A=\tfrac{\sqrt3}4N\,(3p^2-4-p^2\log q).
\]
For $N=4$ this is the octagon, with $\det S\approx0.18020$ and
$A=\Ao\approx3.12605$. For $N=7$ one finds $A\approx3.13866$ and
$\det S\approx0.18611$, and as $N\to\infty$ the values tend to $\pi$
and $3/16$. In the seven-arc walk every angle in the switch metric is
$2\pi/7$, and its determinant exceeds the competitive cap
\eqref{eq:spectral-cap}. Section~\ref{app:forward-long} shows that in a
competitive forward period even the sum of two neighboring angles must
be strictly smaller than $4\pi/7$.
\end{remark}

\subsection{Winding at a forward switch}

\begin{lemma}[Adjacent angles]\label{lem:forward-angle}
At every switch of a competitive normal all-forward period,
the two incident angles satisfy
\(\varphi_k+\varphi_{k+1}<4\pi/7\).
\end{lemma}
\begin{proof}

Write $a_j=p[j]/2$ for the active half-margin of the state. Measure the
angle $\varphi_j$ in the switch metric as in \eqref{eq:switch-angle}
and put $c_j=\cot\varphi_j$. Set
\[
 \kappa=\frac{1}{2\sqrt{\det S}},\qquad \kappa_0=\frac{583}{500},\qquad
 r=\frac{2}{9}.
\]
Lemma~\ref{lem:forward-floor} gives \(a_j>1/\sqrt3\), and the
determinant cap \eqref{eq:spectral-cap} gives \(\kappa>\kappa_0\).
Winding fixes the sum of the \(\varphi_j\). We obtain a local bound by measuring both incident visits at their common switch.

First, every \(\varphi_j\) is acute. Indeed, \(\gamma_j<\rho_j^-\)
by the adjacent product bound, and \(q_j>1\), so
\eqref{eq:reverse-pairing-threshold} gives
\[
 16\sigma_{j-1,j}>-(1-\rho_j^-)(1-\rho_j^+).
\]
The individual switch bounds \eqref{eq:switch-floor} give
\(8\sigma_{j-1}\ge(1-\rho_j^-)^2\) and
\(8\sigma_j\ge(1-\rho_j^+)^2\). Thus \(\cos\varphi_j>-1/2\).
On the other hand, \(\mu_j=4(1+a_j^2)>16/3\) and
\(\sigma_i\ge3/32\) at every switch. The Gram identity gives
\[
 \sin\varphi_j
 =\frac{\sqrt{\det S}}{\mu_j\sqrt{\sigma_{j-1}\sigma_j}}
 <\frac1\kappa<\frac{\sqrt3}{2}.
\]
These inequalities exclude \([\pi/2,2\pi/3)\). In particular,
\begin{equation}\label{eq:forward-cot-floor}
 c_j>\sqrt{\kappa_0^2-1}>\frac{599}{1000}.
\end{equation}

At the switch between visits \(k\) and \(k+1\), write
\begin{equation}\label{eq:forward-angle-coordinates}
 \begin{gathered}
 a=a_k,\quad b=a_{k+1},\quad x=c_k,\quad y=c_{k+1},\\
 u=a+b,\quad v=x+y,\quad z=\frac{1-ab}{u},\quad h=\frac{1-xy}{v}.
 \end{gathered}
\end{equation}
Here \(z>0\) is the unused state half-margin. The momentum read in
the tangent frame in Lemma~\ref{lem:multiplier} satisfies
\(m_j=4\mu_j\sigma_{j-1,j}=4\sqrt{\det S}\,c_j\) by \eqref{eq:gram}.
Thus \(x,y\) are its normalized active coordinates. The third coordinate
\(h\) is determined by \(xy+h(x+y)=1\), just as \(ab+z(a+b)=1\).
The angle addition formula gives
\[
 h=-\cot(\varphi_k+\varphi_{k+1}),\qquad
 0<\varphi_k+\varphi_{k+1}<\pi .
\]
The expressions for \(z\) and \(h\) are symmetric in the two visits.

Pair the forward edge relation
\(\mu_k\mathbf y_{k-1}+\mu_{k+1}\mathbf y_{k+1}
=\tau_k^2\mathbf y_k\) with \(\mathbf y_k\) using \(S\).
By \eqref{eq:gram},
\(\mu_j\sigma_{j-1,j}=\sqrt{\det S}\,c_j\). The central and outer measurements therefore satisfy
\begin{equation}\label{eq:forward-angle-form}
 8\sigma_k=\frac{v}{\kappa u^2},\qquad
 8\sigma_{k-1}=\frac{x+h}{\kappa \tau_{\rm lo}^2},\qquad
 \mu=1+a^2,\quad \tau_{\rm lo}=a+z=\frac{\mu}{u}.
\end{equation}
The first equality uses \(\tau_k=2u\). The second follows by solving
the Gram identity for \(\sigma_{k-1}\), using \(\mu_k=4\mu\) and
\(v(x+h)=1+x^2\). At the central switch
\(8\sigma_k\ge 1-ab/u^2\) by \eqref{eq:switch-floor}, hence
\begin{equation}\label{eq:forward-angle-central}
 v\ge\kappa(a^2+ab+b^2).
\end{equation}

Let \(p=a_{k-1}\) and \(\tau_{\rm hi}=a+p\). The arc factor of visit \(k\) is
\(q_k=\tau_{\rm hi}/\tau_{\rm lo}>1\), and \(ap<1\) at its outer switch, so \(z<p<1/a\).
Define the common quantity
\[
 \chi=u+z-\frac{a(y+h)+b(x+h)+zv}{\kappa}.
\]
Stationarity on visit \(k\) gives the integral identity
\begin{equation}\label{eq:forward-angle-slack}
 \frac{\chi}{u\tau_{\rm lo}}
 =\int_{\tau_{\rm lo}}^{\tau_{\rm hi}} \left[8\sigma_{k-1}-\left(1-\frac{a}{w}+\frac{a^2}{w^2}\right)\right]\,dw .
\end{equation}
Indeed, substituting the shares \(a/\tau_{\rm hi},a/u\) into \eqref{eq:stationary}
and collecting the terms in the two form measurements gives
\[
 8\sigma_{k-1}\tau_{\rm hi}+8\sigma_k u-\frac{2ax}{\kappa\mu}
 =u+\tau_{\rm hi}-\frac{a^2}{u}-\frac{a^2}{\tau_{\rm hi}}-\frac a\mu-a\log(\tau_{\rm hi}/\tau_{\rm lo}).
\]
Insert \eqref{eq:forward-angle-form} and evaluate the integral as
\((8\sigma_{k-1}-1)(\tau_{\rm hi}-\tau_{\rm lo})+a\log(\tau_{\rm hi}/\tau_{\rm lo})+a^2(1/\tau_{\rm hi}-1/\tau_{\rm lo})\). This yields
\eqref{eq:forward-angle-slack} (Claim~\ref{ver:forward-angle-identity}). Interchanging \((a,x)\) and \((b,y)\)
gives the identity on visit \(k+1\), with the same \(\chi\):
the stationarity row is symmetric in its two incident measurements
and shares.

The quadratic in \eqref{eq:forward-angle-slack} equals
\(3/4+(a/w-1/2)^2\). At the outer forward switch \(8\sigma_{k-1}\ge3/4\).
Thus the integral is at most \((p-z)(8\sigma_{k-1}-3/4)\), and \(p<1/a\) gives
\begin{equation}\label{eq:forward-angle-arm}
 \kappa\chi\le u\tau_{\rm lo}(1/a-z)
       \left(\frac{x+h}{\tau_{\rm lo}^2}-\frac{3\kappa}{4}\right).
\end{equation}
This bound and its counterpart on visit \(k+1\) now use only the
four coordinates at the central switch.

\emph{Feasibility at one switch.} It suffices to exclude the simultaneous
inequalities $h\ge r$, the central switch bound
\eqref{eq:forward-angle-central}, and the two incident bounds
\eqref{eq:forward-angle-arm}. We express all four on a single rational box.
Put \(z_0=1-ab\) and define
\begin{equation}\label{eq:forward-angle-polynomial}
 \begin{aligned}
 b_{\rm ang}(a,b,x,y)={}&bu^2(1+x^2)-\tfrac34\kappa_0 b(1+a^2)^2v-\kappa_0 av(u^2+z_0)\\
              &+au\{a(1+y^2)+b(1+x^2)\}+az_0v^2 .
 \end{aligned}
\end{equation}
In \eqref{eq:forward-angle-arm}, subtract the left side from the right
and multiply by \(auv>0\). Using \(1/a-z=b(1+a^2)/(au)\) gives \(b_{\rm ang}\)
with \(\kappa\) in place of \(\kappa_0\). Both terms multiplying \(-\kappa\)
have positive factors. Replacing \(\kappa\) by its lower bound \(\kappa_0\)
therefore gives \(b_{\rm ang}(a,b,x,y)\ge0\). Reflection gives \(b_{\rm ang}(b,a,y,x)\ge0\).

Assume $h\ge r$. The switch and incident-visit bounds require all four expressions
\begin{equation}\label{eq:forward-angle-signs}
 1-xy-rv,\qquad v-\kappa_0(a^2+ab+b^2),\qquad b_{\rm ang}(a,b,x,y),\qquad b_{\rm ang}(b,a,y,x)
\end{equation}
to be nonnegative. We claim that the switch coordinates lie in the single box
\begin{equation}\label{eq:forward-angle-box}
 (a,b)\in[577/1000,81/100]^2,\qquad (x,y)\in[599/1000,11/10]^2 .
\end{equation}
To see this, put \(m=599/1000\). Then \((x-m)(y-m)\ge0\) by
\eqref{eq:forward-cot-floor}; together with \(xy+rv\le1\) this gives
\(v\le(1+m^2)/(m+r)<5/3\) and \(x,y<5/3-m<11/10\).
Both \(a,b>1/\sqrt3>577/1000\). If \(a\ge81/100\), then already
at \(a=81/100,\ b=577/1000\) the quantity \(\kappa_0(a^2+ab+b^2)\)
exceeds \(5/3\), contrary to \eqref{eq:forward-angle-central}.
The same bound holds for \(b\).

Claim~\ref{ver:forward-angle-certificate} gives four nonnegative
weights on \eqref{eq:forward-angle-box} whose weighted sum of
\eqref{eq:forward-angle-signs} is strictly negative throughout the box.
This contradicts \(h\ge r\). Finally \(-\cot\) increases on \((0,\pi)\),
and \(-\cot(4\pi/7)=\tan(\pi/14)>\pi/14>2/9\), as required.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:forward-long}]
Since \(A\le\Ao<\pi\), \eqref{eq:angle-sum} gives
\(\sum_k\varphi_k=(N-1)\pi/3\). The average sum of two adjacent
angles is therefore \(2(N-1)\pi/(3N)\). If \(N\ge7\), this is at
least \(4\pi/7\), in contradiction to Lemma~\ref{lem:forward-angle}.
Thus \(N<7\), and \eqref{eq:walk-twist} gives \(N\equiv1\pmod3\).
The one-visit case was excluded in the proof of Lemma~\ref{lem:switch-winding}. Hence $N=4$.
\end{proof}

\section{Four-arc closure and area}
\label{app:terminal}

Frame closure forces the four arc factors to alternate. Their area then
depends on a single parameter. The equality case fixes the state at
one switch and hence the whole motion.

\begin{proposition}[Identification of the four-arc walk]\label{prop:four-forward}
Among admissible periods of four forward visits, the minimum area is
$\Ao$. Up to cyclic offset its unique normalized trajectory is the
smoothed octagon.
\end{proposition}

\subsection{The closure equations}

Consider a competitive normal all-forward walk. Proposition~\ref{prop:forward-long} gives $N=4$. We now solve the closure
equations for every admissible walk of this length.

\begin{lemma}[Four-arc closure]\label{lem:four-arc-closure}
The tangent transports for four consecutive forward visits with
\(q_0,\ldots,q_3>1\) have product \(R\) exactly when
\begin{equation}\label{eq:terminal-factors}
  q_0=q_2,\qquad q_1=q_3,\qquad q_0^{-2}+q_1^{-2}=1.
\end{equation}
Each such factor sequence determines a unique admissible state path
once the initial control label is fixed.
\end{lemma}

\begin{proof}
Choose the label offset so that the four controls are \(\word{2012}\). In
the coordinates \eqref{eq:tangent-triangular} each transfer matrix in
\eqref{eq:closure} is
\(T(q)\coloneqq h'_0(q)(R')^{-1}
=\left(\begin{smallmatrix}q&-q\\q^{-1}&0\end{smallmatrix}\right)\).
All four switches are forward, so $R^{1-4}=-I$. Thus the return condition is
\(T(q_0)T(q_1)T(q_2)T(q_3)=-I\), equivalently
\(T(q_0)T(q_1)=-(T(q_2)T(q_3))^{-1}\). In entries this reads
\[
 \begin{pmatrix}q_0q_1-q_0/q_1&-q_0q_1\\ q_1/q_0&-q_1/q_0\end{pmatrix}
 =\begin{pmatrix}q_3/q_2&-q_2q_3\\ q_3/q_2&q_2/q_3-q_2q_3\end{pmatrix}.
\]
The off-diagonal entries give \(q_0q_1=q_2q_3\) and \(q_1/q_0=q_3/q_2\),
hence \(q_0=q_2\) and \(q_1=q_3\). Either diagonal entry then reads
\(q_0q_1-q_0/q_1=q_1/q_0\), which is \(q_0^{-2}+q_1^{-2}=1\).

Write \(\bar q_0\coloneqq1/q_0\) and \(\bar q_1\coloneqq1/q_1\). The factor pairs thus lie on
the open quarter circle \(\bar q_0^2+\bar q_1^2=1\).

Put
\begin{equation}\label{eq:terminal-scale}
 \begin{gathered}
 \bar q_{\rm sum}\coloneqq\bar q_0+\bar q_1,\qquad \omega_{\rm rad}\coloneqq(\bar q_{\rm sum}-1)(\bar q_{\rm sum}+3),\\
 \widehat p_0\coloneqq2(\bar q_{\rm sum}-1),\qquad
 \widehat p_1\coloneqq2(1-\bar q_0+\bar q_1),\qquad
 \widehat p_2\coloneqq2(1+\bar q_0-\bar q_1).
 \end{gathered}
\end{equation}
The numerators \(\widehat p_0,\widehat p_1,\widehat p_2\) and the scale
\(\sqrt{\omega_{\rm rad}}\) are positive.
The initial state has margins
\begin{equation}\label{eq:terminal-margins}
 (p_0(X(0)),p_1(X(0)),p_2(X(0)))=\omega_{\rm rad}^{-1/2}(\widehat p_0,\widehat p_1,\widehat p_2).
\end{equation}
Indeed, apply the one-arc map four times and require the final state to
be the twisted copy of the initial state. This gives
\[
 (1+\bar q_0-\bar q_1)p_0(X(0))=(\bar q_{\rm sum}-1)p_2(X(0)),
 \qquad
 (1+\bar q_0-\bar q_1)p_1(X(0))=(1-\bar q_0+\bar q_1)p_2(X(0)).
\]
These equations fix the ratios. The state quadric
\(p_0p_1+p_1p_2+p_2p_0=4\) at \(X(0)\) fixes the positive scale
and gives~\eqref{eq:terminal-margins}.

The calculation also verifies admissibility of every member of the
family.  Since
\[
 \widehat p_0+\widehat p_2=4\bar q_0,\qquad \widehat p_1+\widehat p_2=4,\qquad \widehat p_0+\widehat p_1=4\bar q_1,
\]
the update \eqref{eq:arc-update} exchanges the two inactive margins
at the ends of each arc and fixes its active margin. For the word
$\word{2012}$ this gives
\begin{equation}\label{eq:terminal-permutations}
 (p[0],p[1],p[2],p[3])=
 (p_2(X(0)),p_1(X(0)),p_2(X(0)),p_1(X(0))).
\end{equation}
The unordered triple is the same at every switch. The four exchanges
give the required label twist. Inside each arc one inactive margin grows
and the other decreases, so endpoint positivity suffices. The three margins determine the state at the cut. The arc factors and active margins then determine
the durations. The tangent return and the state return together imply
the frame return, since \(g(t_f)X(t_f)=g(0)X(0)R\).
\end{proof}

\subsection{The area minimum}
Figure~\ref{fig:four-arc-circle} shows the closure parameters and the octagon.

\begin{figure}[htbp]
  \centering
  \begin{tikzpicture}[>=Latex,scale=2.6]
    \draw[->] (0,0) -- (1.21,0) node[right] {$\bar q_0$};
    \draw[->] (0,0) -- (0,1.2) node[above] {$\bar q_1$};
    \draw[walkBlue,very thick] (1,0) arc[start angle=0,end angle=90,radius=1];
    \draw[walkBlue,fill=white] (1,0) circle (0.018) (0,1) circle (0.018);
    \node[below] at (1,0) {$1$};
    \node[left] at (0,1) {$1$};
    \draw[densely dashed,walkRust] (0,0) -- (0.7071,0.7071);
    \fill[walkRust] (0.7071,0.7071) circle (0.024);
    \draw[->,thick,walkBlue] (1.055,0)
      arc[start angle=0,end angle=34,radius=1.055];
    \draw[->,thick,walkBlue] (0,1.055)
      arc[start angle=90,end angle=56,radius=1.055];
    \node[above right,walkRust] at (0.72,0.72)
      {$\bar q_0=\bar q_1=1/\sqrt2$};
  \end{tikzpicture}
  \caption{The closure parameters for four forward arcs. The arrows point
  toward lower area and the marked point gives the octagon.}
  \label{fig:four-arc-circle}
\end{figure}

\begin{lemma}[Minimum area of a four-arc period]\label{lem:four-arc-area}
A four-arc all-forward period has area at least \(\Ao\), with equality
exactly when its four arc factors are all \(\sqrt2\).
\end{lemma}
\begin{proof}
Use the reciprocal factors and the margin numerators in
\eqref{eq:terminal-scale}. By \eqref{eq:terminal-permutations} and the
arc area formula \eqref{eq:arc-area}, the first and third arcs contribute,
in units of $\sqrt3/4$,
\[
 \frac{8\widehat p_2(1-\bar q_0)+\widehat p_2^2\log\bar q_0}{\omega_{\rm rad}}
 \qquad\text{each},
\]
and the other two contribute
\[
 \frac{8\widehat p_1(1-\bar q_1)+\widehat p_1^2\log\bar q_1}{\omega_{\rm rad}}
 \qquad\text{each}.
\]
For example, the first arc has initial margins
\(\omega_{\rm rad}^{-1/2}(\widehat p_2,\widehat p_0,\widehat p_1)\)
in active, growing and decreasing order.
The factor is \(\bar q_0^{-1}\) and the two initial pair sums are
\(4\bar q_0/\sqrt{\omega_{\rm rad}}\) and \(4/\sqrt{\omega_{\rm rad}}\).
On the quarter circle,
\[
 \widehat p_2^2=8(1+\bar q_0)(1-\bar q_1),\qquad
 \widehat p_1^2=8(1-\bar q_0)(1+\bar q_1),
\]
and
\[
 (1+\bar q_0-\bar q_1)(1-\bar q_0)+(1-\bar q_0+\bar q_1)(1-\bar q_1)
       =\bar q_{\rm sum}(\bar q_{\rm sum}-1).
\]
Adding the four terms gives the period area
\begin{equation}\label{eq:terminal-area}
 \begin{gathered}
 A=2\sqrt3\,A_{\rm norm}(\bar q_0,\bar q_1),\\
 A_{\rm norm}(\bar q_0,\bar q_1)\coloneqq
 \frac{4\bar q_{\rm sum}(\bar q_{\rm sum}-1)
       +2(1+\bar q_0)(1-\bar q_1)\log\bar q_0
       +2(1-\bar q_0)(1+\bar q_1)\log\bar q_1}
      {(\bar q_{\rm sum}-1)(\bar q_{\rm sum}+3)}.
 \end{gathered}
\end{equation}
It remains to solve the constrained minimization problem
\[
 \min_{\substack{\bar q_0,\bar q_1>0\\ \bar q_0^2+\bar q_1^2=1}}
        A_{\rm norm}(\bar q_0,\bar q_1).
\]
By symmetry it suffices to prove strict decrease along the lower half
of the quarter circle up to its diagonal.
At \(\bar q_0=\bar q_1=1/\sqrt2\) the area is \(\Ao\), using
\begin{equation}\label{eq:terminal-octagon-value}
 \delta_{\rm oct}
    =\frac{8-4\sqrt2-\log2}{2\sqrt2-1},\qquad
 \Ao=2\sqrt3\,\delta_{\rm oct}.
\end{equation}
To locate the minimum, we use a logarithmic bound.

For \(0<x\leq1\),
\begin{equation}\label{eq:terminal-log}
 \log x\geq\frac{x-x^{-1}}2.
\end{equation}
With $x=e^{-y}$ this is $\sinh y\ge y$, obtained by integrating $\cosh y-1\ge0$.
For a fixed \(c\geq2\), define
\[
 w_c(x)\coloneqq\frac{(2x+c)\log x}{1-x},\qquad 0<x<1.
\]
Its derivative is
\[
 w_c'(x)
 =\frac{(2+c)\log x+(2x+c)(1-x)/x}{(1-x)^2}
 \geq\frac{c-2}{2x}\geq0,
\]
where the first inequality is~\eqref{eq:terminal-log}.
Thus \(w_c\) is nondecreasing.

Swapping the two factors exchanges \(\bar q_0\) and \(\bar q_1\), and the
normalized area in~\eqref{eq:terminal-area} is invariant. It suffices to
follow the half of the quarter circle from \(\bar q_1=0\) toward the
symmetric point. Assume \(0<\bar q_1\leq\bar q_0=\sqrt{1-\bar q_1^2}\), and differentiate
the function \(\psi(\bar q_1)\coloneqq A_{\rm norm}(\sqrt{1-\bar q_1^2},\bar q_1)\).
With \(c\coloneqq2+2\bar q_0\bar q_1\) and \(\bar q_{\rm sum}=\bar q_0+\bar q_1\), cancellation using
\(\bar q_0^2+\bar q_1^2=1\) gives
\begin{equation}\label{eq:terminal-derivative}
 \psi'(\bar q_1)=
 \frac{2\bigl((\bar q_{\rm sum}+1)(w_c(\bar q_1)-w_c(\bar q_0))
                 -\bar q_{\rm sum}(\bar q_{\rm sum}-1)(\bar q_0-\bar q_1)\bigr)}
      {\bar q_0(\bar q_{\rm sum}+1)(\bar q_{\rm sum}+3)^2}.
\end{equation}
For \(\bar q_1<\bar q_0\), the first term in the numerator is nonpositive
because \(c\geq2\), and the second is strictly negative because
\(\bar q_{\rm sum}>1\).  Therefore \(\psi\) decreases strictly up to
\(\bar q_1=1/\sqrt2\).  Equations~\eqref{eq:terminal-area}
and~\eqref{eq:terminal-octagon-value} prove
\[
 A\geq\Ao,
 \qquad A=\Ao\quad\Longleftrightarrow\quad
 \bar q_0=\bar q_1=1/\sqrt2.
\]
\end{proof}

\subsection{Identifying the minimizing trajectory}

\begin{proof}[Proof of Proposition~\ref{prop:four-forward}]

By Lemma~\ref{lem:four-arc-area}, at equality every factor is \(\sqrt2\).
The active margin on each of the four arcs is
\[
 p_{\rm oct}=\frac{2}{\sqrt{2\sqrt2-1}}.
\]
The initial margins in label order \((0,1,2)\), for the word
\(\word{2012}\), are
\[
 \frac{1}{\sqrt{2\sqrt2-1}}
       \bigl(2(\sqrt2-1),2,2\bigr).
\]
A traceless state matrix is determined by its three margins.  Thus these
are the initial state and the control sequence of the smoothed
octagon after a cyclic offset \cite[Section~7.5]{psp}. Each arc has duration
\[
 \Delta t_{\rm oct}=\frac{p_{\rm oct}}2\log\sqrt2
             =\frac{\log2}{2\sqrt{2\sqrt2-1}}.
\]
The one-arc solutions are unique, including for controls specified only
almost everywhere.  With the initial frame normalized to the identity,
the entire state and frame therefore agree with those of the smoothed
octagon after conjugation by the power of \(R\) for the label offset.
The prescribed frame therefore traces the boundary of $K_{\rm oct}$, as identified in \cite[Section~7.5]{psp}.
\end{proof}
Together with Proposition~\ref{prop:forward-long}, this proves Proposition~\ref{prop:terminal}.

\section{Verification claims}\label{app:verification}

The claims below record the finite calculations used in the proofs and
the supplementary identities for reverse runs. Each claim names the
equations it checks. The verification guide gives the corresponding
programs and the coordinates used in them. The marked-center notebook
checks Claims~\ref{ver:mixed-loss}--\ref{ver:short-local}. Interval and
Bernstein checks use closed boxes, including their common faces.

\begin{verification}[Reduction]\label{ver:abnormal}
The reduced costate equations follow by differentiation in the trace
pairing. The polar trace identities in Lemma~\ref{lem:reconstructed-area}
give the speed bound used in Lemma~\ref{lem:casimir-budget}. The exclusion
of abnormal lifts is in Section~\ref{app:arc}.
\end{verification}

\begin{verification}[Switch relations]\label{ver:switch}
The exact arc transport of Lemmas~\ref{lem:arc}
and~\ref{lem:signed-area}, the Gram identity \eqref{eq:gram}, and the
secant and stationarity identities \eqref{eq:master} and
\eqref{eq:stationary} hold as stated.
For example, the two entry signs in \eqref{eq:master} give the secant
arguments \(\tau_{k-1}/q-p[k]\) and \(\tau_{k-1}q-p[k]\).
\end{verification}

\begin{verification}[Reverse-window elimination]\label{ver:reverse}
The supplementary calculation for Lemma~\ref{lem:reverse-four} verifies two weighted
identities for the vertex values at consecutive reverse switches. This
calculation provides a separate check on the proof of that lemma.
\end{verification}

\begin{verification}[Determinant bounds]\label{ver:budget}
The exact stationarity normalization and the rational comparisons in
Lemmas~\ref{lem:elliptic-sheet} and~\ref{lem:mixed-casimir-lower}
give the stated determinant thresholds.
\end{verification}

\begin{verification}[Illustrative periods]\label{ver:examples}
In Remark~\ref{rem:regular} the regular-arc transfer has trace \(q\) and
the area tends to \(\pi\) along the stated branch. The half-period trace,
frame closure, area formula, and limit in Remark~\ref{rem:mixed-family}
hold by exact algebra.
\end{verification}

\begin{verification}[Loss at the preceding turn]\label{ver:mixed-loss}
Use the marked center and \(\xi,u,r\) of Lemma~\ref{lem:mixed-loss}.
Put \(v=\min(1,1+u)\), \(m_0=1-v+v^2/3\). Bound the three entries
on the left of \eqref{eq:mixed-far-floor} by
\[
 \begin{aligned}
 8\sigma_0&\le(3+\xi^2 m_0)/4,\qquad
 8\sigma_{-1}\le1-\rho_0^-+(\rho_0^-)^2,\\
 16\sigma_{-1,0}&\le(2-\rho_0^+)\rho_0^-
           -\xi[2-\xi(1+m_0)]/(4\rho_0^+) .
 \end{aligned}
\]
The last inequality follows from \eqref{eq:reverse-centre-gram} by raising
the diagonal entries and increasing \(\gamma_0\) to \(\rho_0^-\rho_0^+\).
For \(r\le7\xi v/8\) even these bounds violate \eqref{eq:mixed-far-floor}.
To certify the strict gap the notebook sets \(y=r/\xi\),
\(z=\gamma_0/(\rho_0^-\rho_0^+)\). The expression in the positive part
is at least \(\xi(1/2-\rho_0^+zy-\gamma_0\xi y^2/2)>0\).
After division by \(\xi^2v\), the resulting polynomial gap has least
Bernstein coefficient \(23/768\) on the cube in
\((\xi,\rho_0^-/\rho_0^+,8y/(7v),z,v)\).
\end{verification}

\begin{verification}[Stationarity at the forward visit]\label{ver:mixed-forward}
Use the units of Proposition~\ref{prop:mixed-short-forced}, in which $\tau_0=1$.
Use the comparison data \eqref{eq:mixed-comparison} in
\eqref{eq:mixed-forward-residual}. Replacing \(\log q_2\) by its upper
bound \(h+h^2/2+h^3/[3(1-h)]\) and multiplying by
\(\mu_2\tau_1q_2\) gives a lower bound
\(b(\mu_0,m)\) for \(\mu_2\tau_1q_2\bar r_2\).
It is affine in its two arguments separately. At each endpoint of the
moment interval \eqref{eq:mixed-moment}, \(b(1,m)\ge0\) and
\(b(2,m)-b(1,m)\ge0\), so it is nonnegative for \(\mu_0\ge1\).
The inequalities hold for \(0<\xi<1\), \(-1<u\le1/2\), and
\(0<h<1\) subject to \eqref{eq:mixed-duration}. One cube covers \(u\ge0\).
For \(u<0\) the duration bounds coincide at \(\xi=1/(2-3u)\); a cube on
each side completes the check.
\end{verification}

\begin{verification}[Stationarity at the second reverse center]\label{ver:short-local}
Use the units of the transport between the two centers in Section~\ref{app:mixed}, so that $p[0]=1$. Let
\(e_0=\rho_3^--(1-8\sigma_0)/\rho_3^-+2b_0-\gamma_3-16\bar\sigma_{2,3}\)
and \(v_0=8\bar\sigma_3-3/4\). The necessary inequalities after
\eqref{eq:mixed-second-row} give
\[
 e_0\ge0,\qquad
 e_0-\frac{(1-2b_0)^2}{1+2b_0}+\max\{2v_0,v_0/b_0\}\ge0 .
\]
Indeed \(r-\log(2r)-1/(4r)\le0\) for \(r\le1/2\), and
\(\log(2b_0)\le2(2b_0-1)/(2b_0+1)\). Use these in \(\bar r_3\) and
bound \(v_0/r\) at the endpoints of \(b_0<r<1/2\).
The joint inequalities are incompatible with \eqref{eq:mixed-midpoints}
and \eqref{eq:short-scale-range} for \(0<\xi<7/8,\ 0\le u\le1/2,\ 1\le p[3]\le p[1]\).
Writing \(v=(p[2]-p[3])/[\xi(p[2]+p[3])]\) gives \(u\le v\le
(1+u)/(1+\xi^2u)\le1+u\). The notebook ranges over \(v-u\in[0,1]\)
and the full midpoint interval, excluding the two inequalities on
\(87{,}404\) terminal boxes by outward-rounded integer arithmetic.
\end{verification}

\begin{verification}[Forward switch comparison]\label{ver:forward-window}
The two stationarity equations give the weighted identity
\eqref{eq:forward-balance}. The rational comparison at the end of the
proof of Lemma~\ref{lem:forward-floor} is strictly positive in the
three nonnegative coordinates specified there.
\end{verification}

\begin{verification}[Two incident forward visits]\label{ver:forward-angle-identity}
The stationarity equation \eqref{eq:stationary} gives
\eqref{eq:forward-angle-slack} in the coordinates
\eqref{eq:forward-angle-coordinates}. Clearing \eqref{eq:forward-angle-arm}
gives the polynomial in \eqref{eq:forward-angle-polynomial} with \(\kappa\)
in place of \(\kappa_0\). The symbolic check uses a formal variable for
\(\log(\tau_{\rm hi}/\tau_{\rm lo})\).
\end{verification}

\begin{verification}[Adjacent-angle certificate]\label{ver:forward-angle-certificate}
Let \(b_1,\ldots,b_4\) be the four polynomials in
\eqref{eq:forward-angle-signs}, in order. Rescale each coordinate of
\eqref{eq:forward-angle-box} affinely to \([0,1]\), in the order
\((a,b,x,y)\). Define \(\omega_i\) by multiaffine interpolation of the
following integer values at the sixteen corners. Each row gives the
values at the two corners with the indicated final three bits.
\[
\begin{array}{c@{\qquad}rrrr@{\qquad}rrrr}
 \toprule
 &\multicolumn{4}{c}{(0,i,j,k)}&\multicolumn{4}{c}{(1,i,j,k)}\\
 (i,j,k)&\omega_1&\omega_2&\omega_3&\omega_4&\omega_1&\omega_2&\omega_3&\omega_4\\
 \midrule
 (0,0,0)&6&35&49&49&0&43&59&54\\
 (0,0,1)&27&10&70&38&25&3&91&39\\
 (0,1,0)&27&10&38&70&30&25&48&90\\
 (0,1,1)&69&8&60&60&83&0&79&70\\
 (1,0,0)&0&43&54&59&0&70&77&77\\
 (1,0,1)&30&25&90&48&6&8&112&52\\
 (1,1,0)&25&3&39&91&6&8&52&112\\
 (1,1,1)&83&0&70&79&107&0&102&102\\
 \bottomrule
\end{array}
\]
The largest tensor Bernstein coefficient of \(\sum_{i=1}^4 \omega_ib_i\)
in multidegree \((5,5,3,3)\) is
\[
 -\frac{12977579752000390297}{84375000000000000000}.
\]
Indeed, \texttt{checks/forward/check\_winding.py} evaluates the polynomial
on the tensor grid \(x_j=i_j/n_j\), \(0\le i_j\le n_j\),
\(n=(5,5,3,3)\), and inverts the four univariate Bernstein evaluation
matrices over the rationals. The displayed multidegree bounds the degree
in each variable, so interpolation recovers all \(6\cdot6\cdot4\cdot4=576\)
coefficients exactly. The Bernstein basis is nonnegative and sums to one,
as do the multiaffine interpolation weights. Thus every \(\omega_i\) is
nonnegative on the box and the weighted polynomial is strictly negative.
\end{verification}

\begin{verification}[Closure and geometric identities]\label{ver:geometry}
The four-arc closure and area identities in Section~\ref{app:terminal}
and the margin and midpoint identities used in the geometric reduction
hold with the stated orientations and scales.
\end{verification}

\subsection{A supplementary bound for mixed periods}

\begin{lemma}[Lower determinant bound for mixed periods]\label{lem:mixed-casimir-lower}
For a competitive normal period with both directions of switch,
\(\det S>27/256\).
\end{lemma}
\begin{proof}
Suppose \(\det S\le27/256\). By \eqref{eq:gram}, \(\mu_k>4\) and
\(\sigma_{k-1},\sigma_k\ge3/32\) we get \(\sin^2\varphi_k<3/4\), that is
\(|\cos\varphi_k|>1/2\), at every same-sign visit. We determine the
sign from Lemma~\ref{lem:stationary}.

At a reverse center, write \(-\log q_k=\log(\gamma_k/(\rho_k^-\rho_k^+))\)
in \(16\sigma^*_{k-1,k}\). At fixed shares this expression increases with
\(\gamma_k<\rho_k^-\rho_k^+\), and at \(\gamma_k=\rho_k^-\rho_k^+\) it is
\(-1+2\rho_k^-+2\rho_k^+-\rho_k^-\rho_k^+<3/4\) since both shares are
below \(1/2\). Thus \(16\sigma_{k-1,k}<3/4\le8\sqrt{\sigma_{k-1}\sigma_k}\), so
\(\cos\varphi_k<1/2\) and therefore \(\varphi_k>2\pi/3\).

At a visit with two forward switches, \(\log q_k>0\) and
\(\gamma_k<\rho_k^-\) give \(16\sigma^*_{k-1,k}>-(1-\rho_k^-)(1-\rho_k^+)\). By
Lemma~\ref{lem:secant}(a), \(8\sigma_{k-1}\ge \arcmean(\rho_k^-,1)\ge(1-\rho_k^-)^2\)
and likewise \(8\sigma_k\ge(1-\rho_k^+)^2\). Thus
\(16\sigma_{k-1,k}>-8\sqrt{\sigma_{k-1}\sigma_k}\), so \(\cos\varphi_k>-1/2\) and
therefore \(\varphi_k<\pi/3\).

Since \(A\le\Ao<\pi\), \eqref{eq:angle-sum} applies. Every summand is
now positive, and a mixed walk
has a reverse center, which alone contributes more than \(\pi/3\).
\end{proof}
\section{Guide to notation}

This guide collects notation that is shared across proofs. Time derivatives
use a dot. A variation along a family of motions is written
\(\partial_\lambda\) at \(\lambda=0\). The polar angle \(\theta\) belongs
to a frame path and \(\varphi_k\) is an angle in the switch metric.
The symbol $\delta(K)$ denotes packing density. Angle brackets $\mean{a}{b}{c}$ denote the mean of $f_a$ on the interval with endpoints $b,c$.

The control and side labels are taken mod~3, and reference contacts use
indices mod~6. The visit index runs along the extended walk. In
\(\sigma_{i,j}\), both subscripts are visit indices, whereas \(p_i(X)\)
uses a side label. Dot denotes time derivative, and a superscript \(t\)
on a vector or matrix denotes transpose.

The families used in calculations with successive visits come from the
margins, from the arc factors, and from the form. Margin sums, shares,
and ratios use Greek letters. The factors use \(q\), and the form
pairings use \(\sigma\). The switch bound \(\sigma^*_k\) is a function of
two margins because it is compared directly with \(\sigma_k\).
Real scalar variables are set in lower case; \(A\) and its variants denote areas. Vectors are bold, with their scalar components in ordinary type.

\begingroup\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.29\linewidth}p{.64\linewidth}@{}}
\toprule
Symbol & Meaning\\
\midrule
\endhead
\(\SL,\slR,\pair{\cdot}{\cdot}\) & Determinant-one matrices, traceless matrices,
and the trace pairing.\\
\(g,h,X\) & Contact frame, auxiliary determinant-one matrix, and state
\(g^{-1}\dot g\).\\
\(J,R,\Phi,\hs,\hc\) & Complex structure, rotation by \(\pi/3\), upper-half-plane
state chart, ideal triangle, and compact core.\\
\(\mathbf s_r^*,g(t)\mathbf s_r^*\) & Reference midpoint and its image at time \(t\).\\
\(U_T,\e_i,Z_{\mathbf u},P_{\mathbf u}\) & Control simplex, control vertex, control matrix and
its trace normalization.\\
\(p_i(X),p[k]\) & Side margin and active margin of visit \(k\). The side margin is
twice the hyperbolic sine of the distance to its side.\\
\(t,t_f,t_k,\Delta t_k\) & Time, period duration, start of a visit, and duration of that visit.\\
\(N,i_k,\epsilon_k,q(t),q_k\) & Visit count, label, outgoing switch sign,
position parameter, and terminal factor.\\
\(A,A_k,\Ao,\Amar\) & Period area, arc area contribution, octagon area, and signed-sum kernel in margin coordinates (before attaching the switch sign).\\
\(a_j,c_j,h\) in Section~\ref{app:forward-long} & Active half-margin,
cotangent of the switch angle, and negative cotangent of two adjacent
angles' sum.\\
\(\Lambda_1,\Lambda_R,k_0,L\) & Frame and reduced state costates, area
multiplier, and shifted frame costate.\\
\(\mathcal H_{\mathbf u},\widehat\chi_i\) & Hamiltonian and weighted vertex value
\(p_i(X)\mathcal H_{\e_i}\).\\
\(d,d_1\) & Frame costate determinant and \(\sqrt{|d|}\).\\
\(\tau_k,\mu_k\) & Adjacent margin sum \(p[k]+p[k+1]\) and \(p[k]^2+4\).\\
\(\rho_k^\pm,\gamma_k\) & Active margin shares in the two adjacent sums,
and scale \(p[k]^2/\mu_k\).\\
\(S,\mathbf y_k,\sigma_{i,j},\sigma_k\) & Switch form, switch vectors,
pairing \(\mathbf y_i^tS\mathbf y_j\), and its diagonal value. Here
\(12\det S=d\).\\
\(\sigma^*_k,\sigma^*_{k-1,k}\) & Individual switch bound and the cross pairing evaluated at both incident bounds.\\
\(\mean{a}{b}{c},\arcmean(\rho,q)\) & Interval mean of $f_a$ and its expression in margin-share and arc-factor coordinates.\\
\(\alpha(X)\) & Area density of a normalized trajectory.\\
\bottomrule
\end{longtable}
\endgroup

\paragraph{AI statement.}
This paper was generated by ChatGPT-6.2 Astra with some contributions
from Claude Fable 5.2, with prompting from Thomas Hales.

\end{document}